\documentclass[twoside,a4paper,11pt]{article}

\usepackage[margin=24mm,top=24mm,bottom=24mm,headheight=17pt,headsep=14pt]{geometry}
\usepackage{fix-cm,amsmath,amsthm,amssymb,mathtools,mathrsfs,enumitem,xcolor,fancyhdr,microtype,needspace}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{libertinus-type1}
\usepackage{titlesec}

\usepackage[unicode,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\definecolor{ink}{HTML}{111111}
\definecolor{teal}{HTML}{173D5C}
\definecolor{slate}{HTML}{303840}
\hypersetup{colorlinks=true,linkcolor=teal,urlcolor=teal,citecolor=teal,
pdfauthor={Zhu Zhengkang},pdftitle={A single diagonal perturbation and Hilbert modular forms in the Iwasawa main conjecture for ordinary CM fields},pdfsubject={Proposed proof of the ordinary CM main conjecture},
pdfkeywords={Iwasawa theory, CM fields, Hilbert modular forms, Katz p-adic L-functions, character recovery, Fitting ideals, Rankin-Selberg method}}
\setlist{leftmargin=2.25em,topsep=4pt,itemsep=2pt,parsep=1pt}
\bookmarksetup{depth=2}

\titleformat{\section}{\Large\bfseries}{\thesection.}{.55em}{}
\titleformat{\subsection}{\large\bfseries}{\thesubsection.}{.5em}{}
\titlespacing*{\section}{0pt}{16pt plus 3pt}{8pt}
\titlespacing*{\subsection}{0pt}{12pt plus 2pt}{5pt}
\theoremstyle{definition}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\rk}{\operatorname{rank}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Fr}{\operatorname{Fr}}

\newcommand{\coker}{\operatorname{coker}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}
\newcommand{\F}{\mathbf F}
\newcommand{\G}{\Gamma}
\newcommand{\La}{\Lambda}
\newcommand{\m}{\mathfrak m}
\newcommand{\qq}{\mathfrak q}
\newcommand{\ra}{\mathfrak a}

\newcommand{\B}{\mathcal B}

\newcommand{\eps}{\epsilon}
\newcommand{\co}{\overline{\Sigma}}
\newcommand{\OO}{\mathcal O}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{mainresult}{Proposed theorem}
\newcommand{\A}{\mathbb A}
\newcommand{\C}{\mathbf C}
\newcommand{\R}{\mathbf R}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Nm}{\operatorname{N}}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Art}{\operatorname{Art}}

\newcommand{\Fil}{\operatorname{Fil}}
\newcommand{\wh}{\widehat}
\newcommand{\one}{\mathbf 1}

\newcommand{\act}{\mathop{\rm R}\nolimits}
\newcommand{\step}[1]{\par\smallskip\noindent\textbf{#1}\enspace}

\begin{document}
\setlength{\abovedisplayskip}{7.5pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{7.5pt plus 2pt minus 3pt}
\setlength{\belowdisplayshortskip}{6pt plus 2pt minus 2pt}

\thispagestyle{plain}
\begin{center}
\vspace*{0pt}
{\fontsize{17.8}{21.8}\selectfont\bfseries A single diagonal perturbation and Hilbert modular forms\\in the Iwasawa main conjecture for ordinary CM fields\par}
\vspace{6pt}
{\large Zhu Zhengkang\par}
\vspace{1pt}
{\small\href{mailto:zhuzhk25@stu.xjtu.edu.cn}{zhuzhk25@stu.xjtu.edu.cn}\qquad\href{https://orcid.org/0009-0001-9898-0005}{ORCID 0009-0001-9898-0005}\par}
\vspace{1pt}
{31 December 2026\par}
\end{center}
\smallskip
\begin{list}{}{\setlength{\leftmargin}{1.75em}\setlength{\rightmargin}{1.75em}}\item[]\small
\textbf{Abstract. }A product of leading terms can determine a set of character factors without specifying which factor belongs to a given character. We use a single diagonal perturbation to recover this information in the multivariable Iwasawa main conjecture for ordinary CM fields. Varying one entry above a split prime makes a determinant irreducible and forces the character matchings to agree up to a common power. A product of a weight-one Hilbert cusp form and a weight-one Eisenstein series resolves the remaining ambiguity. A projected Fourier coefficient gives divisibilities around a finite orbit. The resulting determinants have constant term one, so they coincide. A mixed coefficient then identifies the power without requiring the diagonal blocks.

For a CM quadratic extension $M/F$ in which every prime of $F$ above $p$ splits, we propose an integral Fitting ideal formula for the strict module and a characteristic ideal formula for each maximal character quotient. The argument allows $p=2$ and absolute ramification at $p$. We give a full ray class tower formulation and specify the correction to the full unit index in the Katz measure.\par\smallskip
\begingroup\raggedright\textit{Keywords.} Iwasawa theory, CM fields, Hilbert modular forms, Katz $p$-adic $L$-functions, character recovery, Fitting ideals, Rankin--Selberg method.\par\endgroup
\end{list}

\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}
Suppose that two families of ideals give the same product over every cyclic character group. Which analytic factor belongs to a specified arithmetic character? Even a complete list of the factors of a product leaves their order undetermined. Raising every character to a fixed power coprime to its order permutes the list and preserves the product. This ambiguity matters in the Iwasawa main conjecture, where the equality is required for each character and, in its integral form, before specialization at the characters of a finite $p$-group.

For an ordinary CM type, the analytic element comes from the $p$-adic interpolation of Hecke values \cite{Kat78,HT93}. The arithmetic module records abelian pro-$p$ extensions subject to local ramification conditions. We work first with a strict module that retains the local primitives. Its square presentation allows us to compare two determinants even at characters where the original values vanish.

\subsection*{The proposed equalities}

\begin{mainresult}
All Galois characters are continuous. Let $M/F$ be CM and let every prime over $p$ in $F$ split in $M$.
Choose a side $\Sigma$ at each pair. Put $\G=\Gal(M_\infty/M)$ for the
compositum of the cyclotomic and all anticyclotomic $\Z_p$-extensions,
$a:G_M\to\G$, $\La=O[[\G]]$. For a finite character $\rho$ of order
prime to $p$, any continuous homomorphism $\delta:G_M\to\Delta$ to a finite
abelian $p$-group and common omissions $S$ as below, put
$\Theta=\rho[\delta][a]$. Let $P^S$ be the pushforward by $\Theta$
of the measure in \eqref{eq:katz-moment}. We count each root-of-unity
orbit once. In Section~\ref{sec:poles} we compare this convention
with the primitive Katz element. Then
\[
     \operatorname{Fitt}_{0,\La[\Delta]}Y^S(\Theta)=(P^S),\qquad
     \operatorname{char}_{\La} X_\theta(M_\theta M_\infty)=(P_\theta).
\]
Here the first module is strict at $\bar\Sigma\cup S$ with specified
primitives. In the second equality $\theta$ is any finite character,
$M_\theta$ its field and $X_\theta$ the maximal character quotient of
the abelian pro-$p$ Galois module allowing ramification only above
$\Sigma$, by $[g]\mapsto\theta(g)[a(g)]$. The omissions in $P_\theta$ are at the support of the conductor away from $p$.
We allow $p=2$ and absolute ramification. With the full unit
index $I_M=[\OO_M^\times:\OO_F^\times]$ of Hida--Tilouine (5.6a),
divide its Katz measure by $p^{v_p(I_M)}$ before forming ideals.
The final paragraph also gives the full ray class tower statement,
including any extra $\Z_p$-directions. Beyond the hypotheses of
classical interpolation the normalization is defined by
\eqref{eq:katz-moment}.
\end{mainresult}

\subsection*{Relation to the strict determinant approach}
The two ideal equalities above are also the targets of \cite{Zhu}. The strict local conditions, the use of finite duality to test two kernels at once, and the comparison in codimension one are common to both papers. We recall the requisite arguments here. The proof below uses no main conjecture assertion from \cite{Zhu}.

In \cite[\S\S1--2, 5--7]{Zhu}, ordinary Eisenstein congruences on $U(2,1)$ supply a divisibility for all labels, and rigidity of the strict determinant rules out the extra factor. Here we start with the leading term of a \emph{product} over a cyclic extension. We first recover character labels up to one common power. We then use a product of Hilbert modular forms to show that this power is the identity. This changes the role of the automorphic argument. Its task is to distinguish the proposed labelling from its translates on a finite orbit.

For background on the imaginary quadratic case see \cite{Rub91,JLK}. For higher degree, Hida and Tilouine formulate the conjecture on the ray class tower \cite[Main Conjecture 1.3.2]{HT94}. Related results under additional hypotheses include Hsieh's Eisenstein congruences \cite[Corollaries 2 and 3]{Hsi14} and the divisibility of Burungale, He, Tian and Ye \cite[Theorem 1.6]{BHTY}. At the end of Section~\ref{sec:last} we keep every free direction in the ray class tower. The normalization matters here. With the conventions of Section~\ref{sec:poles}, the full unit index contributes a factor of $p^{v_p(I_M)}$ to the analytic generator. The example $M=\Q(\sqrt6,\sqrt{-3})$ at $p=3$ shows why this factor cannot always be absorbed into a unit.

\subsection*{How one diagonal entry detects a character}
At a prime of height at most one where the determinant vanishes
and each strict local action is nontrivial, $r$ primes detect
both kernels of dimension $r$.
The mixed coefficient in their inertia variables survives. To compare
it on the two sides, first work at finite characters where the old
matrix is invertible. There the normalized coefficient is a determinant
of local reciprocity values. One polar class on an ordinary abelian
variety gives a product over a cyclic character group. The problem
is to recover a \emph{specified} factor of that product.

Section~\ref{sec:poles} relates the two readings of a polar class, its regular values and its boundary. The regular values supply moments of the measure. The boundary gives a logarithmic determinant. Sections~\ref{sec:reg}--\ref{sec:marking} restore the necessary rank and identify entries of the resulting matrices by local reciprocity. A difficulty remains. Separate factorizations could assign incompatible labels to the same character after restriction.

In Section~\ref{sec:labels} all positions above a given prime initially share a variable. In the Fourier decomposition for a finite group $G$, let $f_\xi$ be the block determinants and $C_\xi$ their diagonal cofactors at a selected index. Vary just one diagonal entry upstairs by $U$. The determinant becomes
\[
  \prod_{\xi\in\wh G} f_\xi+
  \frac{U}{|G|}\sum_{\xi\in\wh G} C_\xi
                      \prod_{\xi'\ne\xi}f_{\xi'} .
\]
Modulo any $f_\xi$, exactly one summand in the linear coefficient survives. This makes the two coefficients coprime, hence the polynomial irreducible. Thus a single perturbation ties together the assignments made in the separate blocks. Under its stated hypotheses, Theorem~\ref{th:reconstruction} yields one $u\in\prod_{\ell\ne p}\Z_\ell^\times$ with $(P^S_\rho)=(D^S_{\rho^u})$ for all the data. The finite $p$-group label is unchanged.

\subsection*{Why a Hilbert modular product suffices}
The final step uses two split places. In Sections~\ref{sec:def-prep}--\ref{sec:def-period} we multiply a parallel weight-one Hilbert cusp form by a parallel weight-one Eisenstein series. An integral Hecke polynomial allows us to bound one Fourier coefficient before decomposing into characters. Rankin--Selberg unfolding computes the projected coefficient. Scaling the two local variables in Section~\ref{sec:last} gives
\[
 \mathcal D_{uv}\mid\mathcal D_v
 \qquad (v=1,u,u^2,\ldots\ \text{on a finite orbit}).
\]
Every determinant has constant term one. Following the divisibilities around the orbit therefore gives equality. The coefficient
$[X_0X_1]\log\mathcal D_v=-\tr(A_{01,v}A_{10,v})$
eliminates both unknown diagonal blocks and forces $u=1$. In particular, the two places used here serve a different purpose from the single diagonal entry used to match factors.

The argument uses automorphic induction and Galois representations for $\GL_2/F$. We construct neither quaternionic periods nor an ordinary family on $U(2,1)$. Two points in the proposed proof especially merit independent verification, namely the passage to finite jets in Section~\ref{sec:poles} and the uniform integral lift before projection in Sections~\ref{sec:def-operator}--\ref{sec:def-period}.

\section{The strict determinant and one deformation}\label{sec:rigidity}
First let $M$ be \emph{any} totally imaginary field of degree $2d$.
Partition the primes above $p$ into $\Sigma,\Sigma'$ of total local
degree $d$ each. Let $a:G_M\twoheadrightarrow\G\simeq\Z_p^h$ be
unramified outside $p$, with the cyclotomic $\Z_p$-extension as a
quotient and each $p$-adic decomposition image of rank at least two.
No involution of $M$ is assumed. Fix a finite character $\rho$ of order
prime to $p$. Allow arbitrary continuous maps of groups $\delta:G_M\to\Delta$ to
finite abelian $p$-groups and all finite sets $S$ away from $p$ containing
the ramification of $\rho,\delta$ there. Put
\[
 \La=O[[\G]],\quad R=\La[\Delta],\quad \Theta=\rho[\delta][a],
 \quad J=\Sigma'\cup S,\qquad J^\dagger=\Sigma .
\]
Work first over the integers $O_0$ of a finite $p$-adic field containing
the finite data. Then extend scalars to the integers $O$ of a finite
extension of $\Frac W(k)$, $k=\overline{\F}_p$, with uniformizer
$\varpi$. We allow further finite coefficient extensions.
Write $\eps$ for the cyclotomic character and use geometric Frobenius.

In the next lemma use $R$ over $O_0$. For $R$-modules $U$ of finite cardinality
define $\Hom_R(Y,U)$ to be the space of continuous cocycles
$z:G_{pS}\to U(\Theta)$, unramified outside $pS$, with local primitives
\[
 z(g)=(\Theta(g)-1)b_v\quad(g\in G_v,\ v\in J),\qquad b_{v_0}=0
\]
at a fixed $v_0\in\Sigma'$. Equivalently take pairs modulo common coboundaries.
Use $(\eps\Theta^{-1},J^\dagger)$ for $Y^\dagger$.
These modules are finitely generated and commute with base change.
Indeed on the kernel of the residual action only the maximal pro-$p$
quotient matters. It is topologically finitely generated by Kummer theory
and finiteness of the class group. Values on generators, coset representatives
and the local primitives give finite coordinates. All relations are linear,
so finitely many suffice.

\begin{lemma}
Some square matrix $B$ presents $Y$ by rows and $B^t$ presents $Y^\dagger$
by rows. Thus $D=\det B$ generates both Fitting ideals. Adding an extra
unramified strict place $l$ multiplies $D$ by $1-\Theta(\Fr_l)$ up to a unit.
\end{lemma}
\begin{proof}
Write $h^i$ and $h^i_v$ for the lengths of global and local cohomology
of $U(\Theta)$. Its Tate dual is $U^\vee(\eps\Theta^{-1})$ with
$(r\lambda)(x)=\lambda(rx)$ on the additive dual.
Finite \href{https://www.jmilne.org/math/Books/ADTnot.pdf\#page=65}{Poitou--Tate duality (Milne, ADT I.4.10)}~\cite{Mil1} gives
$\ell\Hom_R(Y,U)=\ell(Y^\dagger\otimes_R U)$, with $\ell=\log_p|\cdot|$.
Indeed the images of global $H^1$ are exact orthogonal complements, the
primitives contribute $\sum_{v\in J}h^0_v-h^0$ on the first side and
the analogous term on the second. Global and $J$-local Euler characteristics
(Milne, ADT I.5.1 and I.2.8)
agree since $\sum_{v\in J,\ v\mid p}[M_v:\Q_p]=d$. The remaining difference is
$h^2-\sum_v h_v^2+h^{0,*}-\ell\ker(H^{1,*}\to\oplus_v H^{1,*}_v)=0$
by the final exact sequence. Stars denote Tate dual coefficients.
The same proof permits any partition of $S$ between the strict sets.

For a minimal set of $s$ relations on $n$ generators,
$V=\coker(B:R^n\to R^s)$ therefore satisfies
$\ell(V\otimes U)=\ell(Y^\dagger\otimes U)+(s-n)\ell U$.
These lengths determine a finitely generated module over the small complete ring.
Dualizing gives counts of maps to finite targets, hence counts of
surjections by induction on target size. The finite reductions are
mutually surjective, and compactness gives compatible isomorphisms.
If $s>n$, then $V$ splits off $R^{s-n}$, contradicting minimality.
Pad with zero rows to $s=n$ and apply the same argument.
At $l$, strictness kills inertia and leaves a single new generator $b_l$
and the relation $z(\Fr_l)+(1-\Theta(\Fr_l))b_l=0$.
\end{proof}

When $D$ is regular the two modules are mutual duals over $R/(D)$
via $x^t\operatorname{adj}(B)y\bmod D$ in these presentations.
Indeed modulo $D$, $\ker B=\im\operatorname{adj}(B)$ and
$\ker\operatorname{adj}(B)=\im B$, by lifting and cancelling $D$.

Return to the CM tower of the proposed theorem with
$\Sigma'=\co$, complex conjugation $c$ and comparison
$\jmath:\C\simeq\overline\Q_p\hookrightarrow\C_p$.
The decomposition image at every $w\mid p$ has rank at least two.
Indeed the rational relations on semilocal units come from global units
and lie in the plus space. Thus units on either chosen side inject
rationally into the minus quotient of rank $d$, and $\rk\G=d+1$.
For an independent unramified direction take the sum of the local norm
logarithms on a type avoiding $w$. It kills global units, and factors through
$\G$ since its sum with its conjugate is cyclotomic. On $w^h=(b)$
its Frobenius value up to sign is the logarithm of a type norm of $b$,
a $p$-adic unit of complex absolute value $(Nw)^{h/2}$, hence nonzero.

Call a sequence of sets of $r$ new primes and independent
order-$p^{b_n}$ rays there \emph{admissible for the coefficient test}
if the primes are of absolute degree one over distinct rational primes,
the rays are ramified at their own prime only with full inertia,
and $b_n\ge n$. Require that
the new Frobenii have images in $p^{2n}\G$, are eventually trivial
in every fixed finite abelian quotient, and that the rays are
trivial on one another's Frobenii and eventually on each fixed
local group. For each old datum work modulo
$J_n=(p^n,(\G-1)^n)$, using the augmentation ideal of $\G$.
For each new inertia generator substitute $1+T_i$ with $T_i^2=0$.
This respects every order relation. Setting any $T_i=0$ kills
both the new determinant and a compatible Euler distribution $P$.
Indeed the other rays are locally trivial there, and
$1-\Theta(\Fr_i)=0\bmod J_n$ eventually by the binomial theorem.
Thus both are multiples of $\mathcal T=\prod_iT_i$. Normalize
their augmentations before reduction to be the old generators
times the same Euler product. Lift the two coefficients of
$\mathcal T$ to $d_n,p_n\in R$.

\begin{proposition}\label{prop:cross}
Suppose $P$ is integral, respects specialization and the Euler
rule for omissions, and is nonzero on every character branch
as a power series. In its Euler rule allow $\rho$ to be replaced
throughout by $\rho^v$ for a fixed
$v\in\prod_{\ell\ne p}\Z_\ell^\times$. For test primes the two
rules eventually coincide. Suppose for every datum and each test
there is a subsequence along which
\[
                         d_nP-p_n D\longrightarrow0
                                      \quad\text{in }R.
\]
Then $D\mid P$ integrally for all the data.
\end{proposition}
\begin{proof}
It suffices first to test primes $\qq$ of height at most one
containing $D$. Use $A=R/\qq,\ K=\Frac A$.
Each strict local action at $p$ on the corresponding side remains
nontrivial. Taking powers to kill finite labels, two independent
directions give a regular sequence on an open sublattice, also
after scalar twists. Suppose all strict actions elsewhere are
likewise nontrivial. The two kernels over $K$ have common dimension
$r>0$. Any nonzero solution restricts to a nonzero homomorphism
on the closed commutator subgroup. Otherwise it descends to an
abelian group and commuting with a nontrivially acting element
makes it a coboundary, hence zero by normalization and uniqueness
of primitives. Successively avoiding two proper subgroups choose
$u_i$ there with evaluation invertible on both kernels. Take the
lifts in the closed commutator of the absolute Galois group.

Take $h$ outside the two character kernels and
$s_n\equiv\eps(h)\bmod p^{b_n}$ integral. Target
$h u_i h^{-1}u_i^{-s_n}$. The two evaluations are multiplied by
$\Theta(h)-s_n$ and $\eps(h)/\Theta(h)-s_n$, with nonzero
limits in $A$. These targets fix all abelian data and the $p^{b_n}$-th
roots of elements of $M^\times$, by cyclotomic conjugation.
Thus Chebotarev realizes the desired sequence retaining both
evaluations at any chosen fixed precision. Include the roots of units,
principal powers of ideal class generators and the principal relations
for any prescribed finite set of other primes. The residue symbol of
order $p^{b_n}$ then extends to the required ray by taking the class
representatives to one. Choose primes successively, including earlier
rays in the abelian conditions and their primes in the fixed local
conditions. Exhaust the countably many fixed conditions diagonally.
Use the same ray construction below for any positive integer order.

Write $Y_0$ for the old module over $A$ with $a$ generators.
For the limiting evaluations choose one nonzero $s\in A$ such that
$sY_0$ lies in the span of the $r$ cocycle values, and $s$ times the
inverse evaluation on an integral set of complementary basis columns
is integral. Clear denominators before using
$C=A/\m_A^j$, taking $j$ so large that $s^{2(r+1)(a+r)}\ne0$ there.
Over $T=C[T_1,\ldots,T_r]/(T_i^2)$ with $I=(T_1,\ldots,T_r)$
take the new module $Y_*$ and put
\[
 X=\ker\left(Y_*\longrightarrow V=\bigoplus_i T/(T_i)\right).
\]
Send each new primitive $b_i$ to the corresponding basis vector
and all old primitives and cocycle values to zero. The latter
generate $X$ together with $T_i b_i$, since the coefficient of
each $b_i$ must lie in $(T_i)$. In $X/IX$ the
universal cocycle has the old action and tame readings $T_i b_i$.
Since $z(\Fr_i)=\eta_i(\Fr_i)T_i b_i$, modulo these readings it descends to the old problem and vanishes
on the chosen Frobenii. Thus that quotient is killed by $s$ and
generated by at most $a$ elements.

The readings themselves are killed by $s$ in $X/IX$.
Indeed pair the cocycle with the complementary columns by
$(x,b)\mapsto \ell(bx)$ for all additive $\ell:X/IX\to\Q_p/\Z_p$,
using the Tate twist. At old places one side is strict. At new ones
the columns are unramified. Global reciprocity therefore kills the
vector of readings after multiplication by the transposed
complementary evaluation and local diagonal units. Here the old
action and roots of unity are trivial to the required precision.
Use the finite subring generated by the action and complementary
entries and the finite submodule spanned by the readings and
cocycle values. Continuous images here are finite and the
residue field is algebraic over $\F_p$.

Thus $s^2X\subset IX$, so $s^{2(r+1)}X=0$. By Nakayama $X$
has at most $a+r$ generators. Consequently
\[
   0\ne s^{2(r+1)(a+r)}\mathcal T\in
   \operatorname{Fitt}_{0,T}X\,\operatorname{Fitt}_{0,T}V
                  \subseteq(d_n\mathcal T).
\]
In particular $d_n\notin\qq+\m_R^j$ for all large $n$.
But along the subsequence Artin--Rees on $R\bar P\subset R/(D)$
gives $d_n\in ((D):P)+\m_R^j$ eventually. Thus $P\in(D)R_\qq$.

If an old strict place $v\nmid p$ has trivial action modulo $\qq$,
then $p\notin\qq$ since a uniformizer and the Frobenius difference
form a regular sequence. The prime-to-$p$ character is trivial there, since a nontrivial
value survives residue reduction. Thus the Euler rules agree and
$\qq$ contains the augmentation differences for $H=\delta(I_v)$.
Project away $H$, remove $v$, apply induction on the number of
omissions and restore the common Euler factor. The kernel of projection
is killed by $\sum_{h\in H}[h]$, a unit at $\qq$. This gives the
same local result. Finally $P$ is regular by splitting characters
after $p$-inversion. The ring $R$ is reduced and Cohen--Macaulay,
being a finite group ring free over $\La$ and reduced after
$p$-inversion. The minimal primes therefore force $D$ regular,
and the associated primes of $R/(D)$ have height one.
This proves the assertion.
\end{proof}

\section{One pole on each finite quotient}\label{sec:poles}
\begingroup
\newcommand{\PolN}{\mathcal N}
\newcommand{\PolV}{\mathcal V}
\newcommand{\PolG}{\mathcal G}
\newcommand{\PolJ}{\mathcal J}
\newcommand{\PolL}{\mathcal L}
\newcommand{\PolR}{\mathcal R}
\newcommand{\PolM}{\mathcal M}
\newcommand{\Polord}{\operatorname{ord}}
\newcommand{\Polsig}{\operatorname{sgn}}
Let $K$ be any finite extension of the ordinary CM field $M$.
Take all extensions $\Phi=(\tau_1,\ldots,\tau_d)$ of the chosen
embeddings, $2d=[K:\Q]$, and all places $C$ over the chosen $p$-adic
side. Write $\PolN(x)=\prod_j\tau_j(x)$ and
$V=\prod_{w\in C}\OO_w$. The type norm of an ordinary unit is a root
of unity by taking the norm to $M$. Fix $\jmath:\C\simeq\overline\Q_p
\hookrightarrow\C_p$ and use geometric reciprocity throughout.
For an algebraic Hecke character $\lambda$ of parallel type $m$,
that is $\lambda_\infty=\PolN^m$, set
\[
 N_C(y)=\prod_{w\in C}\Nm_{K_w/\Q_p}(y_w),\qquad
 \wh\lambda(y)=\jmath(\lambda_f(y))N_C(y)^m .
\]
The latter descends to a character on the abelian Galois group.
Fix $\alpha$ pulled back from $M$, unramified at all finite places
and of sufficiently divisible weight $k>2$. For class exponent
$H$ on $M$ put $\alpha(\ra)=\PolN(x)^{-k/H}$ if $\ra^H=(x)$,
using the type norm of $M$. Kill the type norms of units by $k/H$.
After powering, its avatar on $M$ takes values in $1+4p\Z_p$
and factors through $\G$, since $\wh\alpha\wh\alpha^c=\eps^k$
and the quotient by its conjugate is anticyclotomic. Indeed its
restriction to units at a selected place is the $k$th power of
the local norm and the remaining ideal class quotient is finite.

For $w\in C$ put $q_w=p^{f_w}$, $e_w=\Polord_w p$ and
$d_w=\Polord_w\mathfrak D_{K_w/\Q_p}$.
Use the additive character $\psi_w$ given by the trace followed by
$a/p^b\bmod\Z_p\mapsto\exp(2\pi i a/p^b)$ and give units multiplicative
mass one. For a local character $\nu$ in the range below put
\[
 V_w=(1-q_w^{-1})q_w^{-d_w/2},\quad
 \PolV_C=\prod_{w\in C}V_w,\qquad
 G_w(\nu)=V_w\sum_{r\in\Z}\int_{\OO_w^\times}
       \nu(\pi_w^r u)\psi_w(\pi_w^r u)\,d^\times u .
\]
The negative tail vanishes by orthogonality. Take positive square
roots and transport them by $\jmath$. With conductor-zero
phase $\psi_w(\pi_w^{-d_w}\,\cdot)$ and the corresponding factor
$1-q_w^{-1}$ write $G_w^0$. Thus
$G_w(\nu)=q_w^{-d_w/2}\nu(\pi_w)^{-d_w}G_w^0(\nu)$.
For $Q=q_w$, $z=\nu(\pi_w)$, $h$ the conductor exponent and
$\psi^0(x)=\psi_w(\pi_w^{-d_w}x)$ one has
\[
 G_w^0(\nu)=\begin{cases}
   (1-Q^{-1}z^{-1})/(1-z),&h=0,\\
   Q^{-h}z^{-h}\displaystyle\sum_{u\bmod\pi_w^h}^{\times}
                 \nu(u)\psi^0(u/\pi_w^h),&h>0.
 \end{cases}
\]
Replacing $\pi_w$ by $a\pi_w$ in the ramified formula changes
the sum by $\nu(a)^{h+d_w}$, cancelled by the prefactor.
For $h=0$ combine the geometric series with the average $-1/(Q-1)$
on the shell $r=-1$. For $h>0$ only $r=-h$ remains by primitivity.

\begin{proposition}\label{prop:poles}
Let $B$ be a finite set of finite places disjoint from $C$ containing
all remaining places over $p$. Put $b=|B|-1$,
$h_B=\#\mathrm{Cl}(\OO_{K,B})$, $w_K=\#\mu(K)$.
There is an integral measure $P_K^B$ on
$\PolG=G_{K,C\cup B}^{\rm ab}$ with values in a fixed $O$ as in
Section~\ref{sec:rigidity}. For $m\ge1$ and $\lambda$ as above
unramified off $C\cup B$,
\begin{equation}\label{eq:katz-moment}
 P_K^B(\wh\lambda)=\Pi_K^{-m}\jmath\left(
     \Gamma(m)^d L_{\rm fin}^{C\cup B}(0,\lambda)
                        \prod_{w\in C}G_w(\lambda_w)\right),
 \qquad \Pi_K=\Pi_M^{[K:M]} .
\end{equation}
The superscript omits all indicated factors. For any finite list of
additive characters $\eta_i$ of $\PolG$ with values in $\Z_p$ or
$\Z/p^{a_i}$ put $\vartheta=\prod_i(1+X_i)^{\eta_i}$ and let $a$
be the least finite $a_i$, or $\infty$. For any $v_*\in B$,
through total degree $b$ one has
\begin{equation}\label{eq:pole-lead}
 P_K^B(\vartheta)=
 \pm\frac{h_B}{w_K}\jmath(\PolV_C)
 \det\begin{pmatrix}
      (\log_p\jmath\tau_j)_{1\le j\le d}\\
      (\sum_i X_i\,\eta_i\circ\Art_v)_{v\in B-\{v_*\}}
     \end{pmatrix}
                  +O(p^{a-c}).
\end{equation}
Columns are a basis of the $B$-units modulo torsion. The sign
uses fixed orders and orientations. With $K$ and the numbers of
places and variables fixed, $c$ is independent of the conductors,
places and exponents. The error is coefficientwise and zero for
$a=\infty$. Finite exponents
are lifted on the basis of the joint finite quotient. At a new
place away from $p$ a ramified $p$-power character has conductor
exponent one. Omitting an extra place $v$ and projecting to old
characters multiplies the measure by $1-[\Fr_v]$.
\end{proposition}

\begin{proof}
We draw on
\href{https://annals.math.princeton.edu/2025/202-1/p01}{Kings--Sprang}~\cite{KS}
and the \href{https://github.com/constantterm/gln/tree/9924a353b78b2920c20fdf585ae0e302d6206451/ArtinConjecture/SolubleLayers/ZetaCocycles/KroneckerCocycle}{Kronecker cocycle in \texttt{constantterm/gln}}~\cite{gln}.
We prove the comparison here for arbitrary absolute ramification.
At each finite quotient the same simple poles give the determinant
by their boundary and the moments by their regular value.

\step{The finite calculation.}
Fix an ordered basis $u$ of ordinary units modulo torsion.
Our directions are these units and finitely many nonzero integral
elements $g$ which are units at $C$.
On compactly supported locally constant tests $A(x,y)$ on
$\A_{K,f}^C\times V^\times$ let $(gA)(x,y)=A(gx,gy)$.
We construct an alternating function $E(g_1,\ldots,g_{d-1}\mid A)$,
linear in the tests, for any finite calculation. It has norm bounded
by a constant depending only on $K$ times the sup norm of the test.
For $A(0,y)=A_0$ constant it satisfies
\begin{equation}\label{eq:pole-boundary}
 \sum_i(-1)^{i-1}E(g_{\widehat i}\mid(g_i-1)A)
   =\pm \frac{\jmath(\PolV_C)}{w_K} A_0
                         \det(\log_p\jmath\tau_j(g_i))_{i,j=1}^d .
\end{equation}
For tests invariant under all ordinary units with zero origin row
and algebraic values it satisfies, with $\psi_C=\prod_{w\in C}\psi_w$,
\begin{equation}\label{eq:pole-units}
 E(u\mid A)=\lim_{m=n!}\Pi_K^{-m}\jmath\left(
 \Gamma(m)^d\PolV_C\sum_{x\in K^\times/\OO_K^\times}
     \frac{\int_{V^\times} A(x,y)\psi_C(x/y)\,d^\times y}{\PolN(x)^m}
                                                       \right).
\end{equation}
Here values inside $\jmath$ are complex. The angular integral bounds
the denominators at $C$, so the sum converges absolutely for $m>2$.

\step{One lattice.}
Write $\mathfrak D_C=\prod_{w\in C}\mathfrak D_w$ and $q=p^N$.
Take $N$ large enough that the angular tests factor through
\[
                          U_N=(V/q\mathfrak D_C^{-1})^\times .
\]
Inversion preserves Haar measure and permutes the additive unit
cosets modulo $q\mathfrak D_C^{-1}$. Thus the numerator integral in
\eqref{eq:pole-units} equals
\[
 \one_{q^{-1}V}(x_C)\,|U_N|^{-1}
                  \sum_{y\in U_N}A(x,y)\psi_C(x/y).
\]
Indeed the trace annihilator of $q\mathfrak D_C^{-1}$ is $q^{-1}V$.
Choose a fractional ideal $\m$ with $\m_C=q^{-1}V$ and small enough
elsewhere to be a period for all tests. Approximation identifies the
first variable modulo periods with
$\mathcal X=\{x\in K:x_C\in q^{-1}V\}/\m$. The tests now have finite
support on $\mathcal X\times U_N$. Every direction preserves the
lattice and has finite fibres there.

Use coordinates $x^\flat=(\tau_j(x)/a_j)_j$ with scalars $a_j$ fixed
below. The torus $D=\C^d/\m^\flat$ is isogenous to $[K:M]$ copies
of the CM abelian variety for $M$, by the invertible embedding
matrix of a basis over $M$. Choose
$\m$ with $q\m\subset\OO_K$. Over the integers of a fixed finite
extension of the completed maximal unramified field at $p$ it has
a good model $\mathcal D$. Indeed for the lattice $\OO_K$ this follows
from CM theory and
\href{https://annals.math.princeton.edu/1968/88-3/p05}{Serre--Tate, Theorem 6}~\cite{ST}.
The two place idempotents for $C,C^c$
on the $p$-divisible group have heights $d,d$ by the Betti lattice,
and dimensions $d,0$ by the Lie module after inverting $p$. Thus
the complementary group and the dual of the selected group are
\'etale. All points of $\mathcal X$ have only \'etale $p$-part.
To pass from the original lattice to $q\m$ use multiplication by
an integer $c$ with $c\OO_K\subset q\m$. Its kernel on the
selected part is the full $[c]$-kernel, and all other parts are
\'etale, hence constant. Quotient by this finite flat subgroup
and rescale by $q^{-1}$. This also proves the fixed base assertion.
All points of $\mathcal X$ are disjoint sections over this base,
as are their inverse images under the directions, since the latter
are units at $C$.

Over this strictly henselian base mark the connected torsion by
$\mu_{p^\infty}\otimes V$, using $\jmath(e^{2\pi i/p^r})$ and the
selected Betti labels $\m_C\xrightarrow{q} V$.
The generic markings descend and extend by Cartier duality, since
both duals are constant. They give the formal marking since on
every Artin thickening points reducing to zero are killed by
some $p$-power.
Write $\tau_{j,p}=\jmath\tau_j$ also for its continuous extension
to the relevant completion. In the multiplicative marking for the lattice $\OO_K$ the $j$th
unscaled complex tangent vector maps to $\Omega_j e_j$ by
$\OO_K$-linearity, with $e_j$ the embedding idempotent of
$V\otimes_{\Z_p}\C_p$. Choose $a_j$ so that $|\jmath(a_j)\Omega_j|_p=1$.
One can first choose an algebraic vector on that tangent eigenline
and then scale by an algebraic number of the requisite valuation.
With an algebraic basis so chosen each $\jmath(a_j)\Omega_j$
lies in the fixed base field after one enlargement. Put
$\Pi_K=\prod_j\Omega_j$. Inclusion of the lattices
$\OO_M\to\OO_K$ is diagonal on complex coordinates over each
embedding. In the markings it is inclusion of the selected local
rings, carrying an embedding idempotent to the sum of those above
it. The differentials therefore give $\Pi_K=\Pi_M^{[K:M]}$.
The logarithmic tangent matrix of $D$ in an integral basis of $V$ is
\[
     \B_{\bullet j}=q\,\jmath(a_j)\Omega_j e_j .
\]
Indeed an integer $c$ with $c\OO_K\subset\m$ induces multiplication
by $c$ in physical coordinates and by $cq$ in the markings.
Take $N$ large enough also that $\B$ has entries in $p^2\OO_{\C_p}$.

\step{Integral poles.}
For $y\in U_N$ let $\chi_y(x)=\psi_C(x/y)$ on $x_C\in q^{-1}V$.
Use the flat line bundle $\PolL_y$ of multiplier $\chi_y$ on $\m$,
so $F(z+x^\flat)=\chi_y(x)F(z)$. It descends integrally under $[q]$.
The descent character is trivial on the complementary torsion and
on $\mu_q^d$ is the reduction of
$m_y(t)=\sum_{w\in C}\Tr_{K_w/\Q_p}(t_w/y_w)$ for $t\in V$.
This follows by the Betti labels and is nontrivial for large $N$
by the inverse different. Consequently $H^i(\mathcal D,\PolL_y)=0$
for every $i$. Indeed on the special fibre first quotient by the
\'etale part of the kernel of $[q]$. The remaining map is a
$\mu_q^d$-torsor, whose structure sheaf pushforward is graded by
characters, with $\PolL_y$ a nonzero degree summand. Translation
acts trivially on structure sheaf cohomology of the intermediate
abelian variety. Indeed the action varies regularly by
\href{https://stacks.math.columbia.edu/tag/02KE}{flat base change}
and is constant by properness and connectedness. Restricting this
trivial action to the group scheme gives vanishing on that summand.
The uniformizer sequence and Nakayama give integral vanishing.

Take the sum over $y$, with commuting pullbacks
$(T_g F)_y=(\det g)[g]^* F_{gy}$, $\det g=\prod_j\tau_j(g)$,
transported by $\jmath$ over the good model. The identification
$[g]^*\PolL_{gy}=\PolL_y$ follows from the descent characters and
rigidification. At each support point put the simple local class
\begin{equation}\label{eq:pole-localclass}
          \frac{P}{|U_N|}\,A(x,y)\chi_y(x)
                      \left[\frac1{\prod_j(z_j-x_j^\flat)}\right]
\end{equation}
in the flat frame, using any lift of $x$. Here $P=\jmath(\PolV_C)$, read on the complex side as $\PolV_C$.
For indicator tests these classes are defined over the fixed base
although the written
phase can have high order. In the $[q]$-trivialization at $x^\flat/q$
the connected component is in $D[q]$, labelled $qx_C\bmod qV$.
Its descent character is $\chi_y(x)$ by $m_y(qx_C)/q$.
Subtract this component. The multiplier rule now multiplies the
coordinate by $\chi_y(x)^{-1}$, cancelling the phase, and the
remaining lift has only \'etale and prime-to-$p$ parts.

Precisely, the simple pole means the image of
$\operatorname{Ext}^d(\OO_{\rm section},\PolL_y)$ in local cohomology.
The Koszul resolution identifies it with the determinant of the
normal bundle times the fibre. Thus passing to smooth algebraic
parameters multiplies the numerator by the coordinate Jacobian
on the section. Only first derivatives are needed. The columns $e_j$ form the inverse embedding
matrix, so
\[
 v_p(\det\B)=Nd-\tfrac12\sum_w f_w d_w,\quad
 v_p(|U_N|)=Nd-\sum_w f_w(d_w+1),\quad
 v_p\big(P\det\B/|U_N|\big)=0 .
\]
The flat frame at the chosen lift has unit norm by rigidification.
Thus each displayed class is integral for integral tests. Taking
the quotient by $q\mathfrak D_C^{-1}$ in the angular variable is
essential to this equality.
The resulting class $Z(A)$ satisfies $Z(gA)=T_g Z(A)$ since the
inverse Jacobian cancels $\det g$, and its restriction at zero
vanishes for $A(0,y)=0$.

\step{Lifting the polar class.}
Let $Q_0\subset\mathcal X$ contain zero and the supports for this
calculation, closed under ordinary units. It is finite since each
point is torsion. Adjoin all inverse images under the directions
successively to form $Q_1,\ldots,Q_{2d}$. Write $C_i^\bullet$ for
the complex of sections on $\mathcal D-Q_i$ starting in degree one,
augmented in degree zero by global sections, here zero. Use
\href{https://stacks.math.columbia.edu/tag/0FKR}{Godement resolutions}
on the complements. Pullback on products of stalks and successively
on cokernels gives commuting chain maps. Form $D^\bullet$ in the
same way for the spectrum of the local ring at the special origin
and the complement of the zero section there. Its degree zero
consists of local sections. Restriction is compatible since no
other section meets this origin. These complexes compute local
cohomology with support by global vanishing and local affineness.
They are exact below $d$ since each section is cut out by a regular
sequence of length $d$. The same holds in the special fibre, so
degree $d$ is torsion free. Thus the identities of polar classes
can indeed be checked on the generic fibre.

For alternating maps of tuples of directions linear in tests define
\[
 (\nabla H)(g\mid A)=\sum_i(-1)^{i-1}(T_{g_i}-1)H(g_{\widehat i}\mid A),
 \quad
 (\sigma H)(g\mid A)=\sum_i(-1)^{i-1}H(g_{\widehat i}\mid(g_i-1)A).
\]
Restrict to the next complement as necessary. These operators
anticommute, square to zero and commute with the vertical differential
$\partial$. Put $\delta=\nabla-\sigma$. On tests supported in
$Q_{d-j}\times U_N$ successively take integral alternating lifts
$Z_j\in C_{d+j}^{d-j}$, and on zero-row tests there take
$H_j\in D^{d-1-j}$, for $0\le j<d$, with
\[
 [Z_0]=Z(A),\qquad \partial Z_j=\delta Z_{j-1}\quad(j>0),
 \qquad \partial H_j=\operatorname{res}Z_j-\delta H_{j-1},
                         \quad H_{-1}=0 .
\]
The first obstructions vanish by equivariance and zero restriction,
then by low-degree exactness. Take preimages on indicator bases and
ordered subtuples. For a tuple $I$ choose the $y$-component to
depend only on the input slice $(\prod_{i\in I}g_i)y$.
Indeed in $\delta$ the identity terms cancel, both remaining
terms use that slice, and vertical lifting is componentwise.
Finally $\delta Z_{d-1}=0$ by $C_{2d}^0=0$
and exactness (equivariance for $d=1$).
For a constant origin row the tests $(g_i-1)A$ have zero origin
row. Thus $E_j=\operatorname{res}Z_j+\sigma H_{j-1}$ for
$0\le j\le d$, $Z_d=0$, satisfy
$\partial E_j=\nabla E_{j-1}$. The last entry $E_d=\sigma H_{d-1}$
modulo all $T_g-1$ depends only on $[E_0]$. Indeed differences
of lifts can be written successively as
$\partial W_j+\nabla W_{j-1}$ by low-degree exactness.

\step{Reading at the origin.}
In multiplicative parameters substitute $Y=\exp(\B z)$ componentwise
and put $\PolR=\C_p\langle z_1,\ldots,z_d\rangle$, the Tate algebra.
This maps $\operatorname{Spec}\PolR$ to the local scheme above
since $Y-1$ has norm at most $p^{-2}$, so completed local
series converge. The inverse image ideal of the origin is $(z_j)$.
Indeed smooth parameters and $Y-1$ differ by an invertible matrix of
integral series, and $\exp((\B z)_i)-1$ is $(\B z)_i$ times an integral
unit. In the flat frame the pulled back modules are
\[
       \PolM_y=e^{s_y\cdot z}\PolR,\qquad
       s_{y,j}=\jmath(a_j)\Omega_j\,\tau_{j,p}(y)^{-1},
                           \qquad |s_{y,j}|_p=1 .
\]
The exponential is a formal basis. Indeed on the source of $[q]$ a
rigidified integral generator has the form
$(Y')^{m_y}H((Y')^q-1)$ with $H$ an integral unit series.
Use the free basis $(Y')^\alpha$, $0\le\alpha_j<q$, over series in
$(Y')^q-1$, obtained modulo $p$ by grouping exponents and triangular
change of basis, then by $p$-adic lifting. The coaction grades this
basis. Removing the binomial power $(Y')^{m_y}$ leaves degree zero.
Substitute $Y'=\exp(\B z/q)$ formally and use $m_y \B/q=s_y$.
In particular integral local sections give integral coefficients
after removing the exponential basis. For representatives
$y'\equiv gy\bmod q\mathfrak D_C^{-1}$ the difference
$\diag(\jmath\tau_j(g))s_{y'}-s_y$ lies in $p^{N-O(1)}\OO_{\C_p}^d$.
Only its exponential is needed to change frames over $\PolR$.

In the frame $F=e^{s\cdot z}\sum_\nu H_\nu z^\nu$, use the
following isometry to $\C_p\langle X_1,\ldots,X_d\rangle$:
\[
 \mathscr M_s F=\sum_\nu H_\nu\prod_j
        s_j^{-1-\nu_j}(X_j-1)\cdots(X_j-\nu_j).
\]
The falling factorials are a monic integral triangular basis,
so this and its inverse extend by completion from polynomials.
At positive integers $m_j$ the value is
$\prod s_j^{-m_j}(\prod\partial_{z_j}^{m_j-1})F(0)$.
In particular for $\partial_m=\prod_j\partial_{z_j}^{m-1}$,
\[
 \PolJ_s(F)=(\mathscr M_sF)(0)
    =\lim_{m=n!}\partial_mF(0)
    =\sum_\nu(-1)^{|\nu|}H_\nu\prod_j \nu_j!s_j^{-1-\nu_j}
\]
since $s_j^{n!}\to1$. This is inverse differentiation in all
coordinates since $\|\partial_{z_j}^a\|\le |a!|_p$ on the series
after removing the frame, so $s_j+\partial_{z_j}$ is invertible.

Compute the local lifts in the augmented \v Cech complex on
the coordinate opens of $\operatorname{Spec}\PolR$.
The common Godement--\v Cech double complex compares them by
\href{https://stacks.math.columbia.edu/tag/01X8}{affine intersections}~\cite{Sta},
preserving the augmentation. It suffices to use simple poles:
in degree indexed by $I$ use $z_I^{-1}\PolM_y$, $z_I=\prod_{i\in I}z_i$.
This subcomplex is exact below $d$, being Koszul on the coordinates.
It contains the initial pole $e^{s\cdot z}/\prod z_j$ with its
prescribed numerator. Thus it supplies lifts with the same terminal
class by independence. In the full localization low exactness
also follows by grouping terms by their negative coordinates.

Send $F/z_I$ to $(\prod_{i\in I}s_i)(\mathscr M_sF)(X+\one_I)$.
Inclusions now multiply by $X_j$ by the falling factorial rule.
With $s=s_y$, $s'=s_{gy}$ and $u_j=\jmath\tau_j(g)$, $T_g$
takes slice $gy$ to $y$ by multiplication by $r^X=\prod r_j^{X_j}$,
$r_j=u_j s'_j/s_j$ sufficiently close to one. For regular terms
check positive integer weights by the chain rule and use analytic
uniqueness. For $F/z_I$ the numerator becomes
$T_gF/\prod_{i\in I}u_i$ and
$r^{X+\one_I}\prod_{i\in I}(s_i/u_i)=r^X\prod_{i\in I}s'_i$.
Only for the boundary pass to formal series at $X=0$.
Multiply each slice by
$\exp(\sum X_j\log_p s_j)$ and sum. This intertwines $T_g$ with
multiplication by $\exp(\sum_j X_j\log_p u_j)$.
Evaluation at zero on regular terms is $\PolJ=\sum_y\PolJ_{s_y}$,
integral and invariant.

For the $d$ directions let $\ell_{ij}=\log_p\jmath\tau_j(g_i)$.
Write the horizontal differences as
$\exp(\sum_j\ell_{ij}X_j)-1=\sum_j C_{ij}(X)X_j$,
$C(0)=\ell$. With vertical and horizontal exterior bases $e_j,f_i$
the total differential is wedging by
$\sum_j X_j(e_j+\sum_i C_{ij}f_i)$.
The product $\bigwedge_j(e_j+\sum_i C_{ij}f_i)$ therefore lifts
the unit top vertical class, with terminal coefficient $\det C$
up to the degree sign. The initial pole in each slice maps to
one before the formal factor, so the summed initial class modulo
$(X)$ is $P A_0$. Low exactness of the vertical Koszul complex
and independence of lifts now give
$\PolJ(E_d)=\pm P A_0\det\ell$ even for singular $\ell$.

\step{Reading on ordinary units.}
More generally let $A$ have zero origin row and
$uA=(\det u)^m A$ for all units, with $m\ge1$. In the lifts along
the free units divide each entry by the product of $(\det u_i)^m$
over its directions. This replaces $\delta$ by the Koszul
differential for $(\det u_i)^{-m}T_{u_i}-1$.
With $r=d-1$, the $Z_j$ give a class of degree
$r$ on the complement of $Q_{2d}$ with this differential.
The support sequence and global vanishing identify cohomology
in degree $r$ with polar classes, with all lower groups zero.
Thus the Koszul spectral sequence in total degree $r$ has only
the invariant polar classes. Omitting zero from the support gives
the extension across zero.
Modulo these same differences its restriction at zero is
$H_{d-1}(u\mid A)$ up to sign. The equations for $H_j$ identify
the restrictions on the punctured local scheme, and low-degree
exactness of the augmented complex gives injectivity from the
unpunctured one in total degree $r$. Indeed taking the bounded
Koszul total complex preserves vanishing of the supported term
below $d$. For $R_u$ denoting pullback with slice permutation one has
$\partial_m((\det u)^{-m}T_u)=R_u\partial_m$. Evaluation at zero
therefore descends after summing over the slices.

At finite level descend the good model, the required \'etale
sections, the connected marking at level $q$ and the rigidified maps
to a finite extension of $\Q_p$ in our base. The finite \'etale
data including the dual marking split over a finite unramified
extension of a field of good reduction. Use algebraic parameters
for the pole Jacobian, whose valuation was computed in the marking.
The phase has cancelled. Take integral indicator lifts there first.
Restrict the extended total class to finite jets, without commuting
infinite stalk products with scalar extension. Use the formal
exponential in the transported algebraic tangent basis. This is
defined over the same field after a finite enlargement, by uniqueness
of the logarithm in characteristic zero. Over $\C$ it is the Taylor
series of the uniformization, and in the multiplicative marking it
has expression $Y=\exp(\B z)$. The rigidified frame pulled through
the inverse branch of $[q]$ at zero is the flat frame on both sides,
since that branch takes $z$ to $z/q$. Restriction to the jet of order $d(m-1)$ through the local scheme
therefore commutes with $\jmath$. On the global open with zero
restored, forward analytification commutes with this restriction by
naturality of pullback on stalk resolutions. More precisely, write
$\mathscr U$ for this open, $\mathscr J_n$ for the jet sheaf at zero,
$n=d(m-1)$ and $H^r_u$ for cohomology of the twisted Koszul total
complex. After transport of the finite data to $\C$ the square
\[
 \begin{array}{ccc}
 H^r_u(\mathscr U,\oplus_y\PolL_y) &\longrightarrow&
 H^r_u(\mathscr J_n\otimes\oplus_y\PolL_y)\\
 \downarrow &&\downarrow\scriptstyle\sim\\
 H^r_u(\mathscr U^{\rm an},\oplus_y\PolL_y^{\rm an})&
 \longrightarrow&H^r_u(\mathscr J_n^{\rm an}\otimes\oplus_y\PolL_y^{\rm an})
 \end{array}
\]
commutes. Only the right-hand arrow needs to be an isomorphism.
The jets agree modulo twisted differences. In the flat frame the map from the Dolbeault resolution
to the jet sheaf is zero in positive degrees and in degree zero is
$f\mapsto\sum_{|\nu|\le d(m-1)}(\partial_z^\nu f)(0)z^\nu/\nu!$.
This equivariant chain map extends holomorphic jet restriction.
Composing with $\sum_y\partial_m|_0$ is the same as differentiating
coefficients first and then restricting to zero, since $\partial_m$
commutes with $\bar\partial$ and intertwines the actions.
No entry of $\B$ is transported back.

We verify the complex normalization. In this calculation write
$u_{ij}=\tau_j(u_i)$, $L_{ji}=2\log|u_{ij}|$, $l\in\R^r$,
$h_j=\exp((Ll)_j)$, $S=\sum_j h_j|z_j|^2$ and
$c_j=h_j\bar z_j/S$. With $\nabla_0=\bar\partial_z+d_l$ the form
\[
          \omega=(d-1)!\sum_j(-1)^{j-1}c_j
                              \bigwedge_{k\ne j}\nabla_0c_k
\]
is closed off zero since $\sum z_jc_j=1$. Its pure Dolbeault
part represents the simple pole up to sign. Indeed on $e$ coordinate
opens use the determinant with their coordinate rows divided by
the coordinates, then $c$ and $d-e-1$ rows of $\bar\partial c$,
wedging in row order. Adjoining the dependent column of pairings
with $z$ gives the successive \v Cech--Dolbeault identities by
expansion. At $e=0$ the repeated rows give $(d-1)!$, and the final
coordinate determinant is $1/\prod z_j$.

Sum $\partial_m\omega(l,z-x^\flat)$ with the coefficients in
\eqref{eq:pole-localclass} over all lifts of the support. To include
$m=1,2$, first multiply each differentiated summand by
$S(l,z-x^\flat)^{-ds}$. For $\Re s$ large this converges normally.
It continues smoothly off the supports to a neighborhood of zero
parameter. Indeed in each coset the multiplier on $\m$ is nontrivial.
For $v\in\m$ with $\chi_y(v)\ne1$, shifting the argument of the
kernel by $v^\flat$ multiplies its twisted sum by $\chi_y(v)$.
Thus one can apply the forward difference $a$ times and divide by
$(\chi_y(v)-1)^a$. On compact sets the resulting kernels at infinity
are $O(\|x^\flat\|^{-dm-2d\Re s-a})$, also for any fixed derivatives
in $z,l$, by homogeneity. For $a=d+1$ this is summable for
$\Re s>-1/(2d)$ even at $m=1$. Near a support point split
the kernel by a smooth compact cutoff equal to one at zero. Its
singular part gives a locally finite sum, its smooth part satisfies
the same difference estimate. Off the supports the full difference
formula commutes with differentiation at $s=0$, hence the sum is
closed. The smooth remainder at each pole is closed there by
continuity. Apply Stokes only at $s=0$.
The multiplier and unit transformations follow by continuation.
In particular ordinary pullback with slice permutation translates
$l$ by the corresponding unit vector, since $uA=(\det u)^m A$.
Integration on the coordinate faces of the unit cube, with unused
coordinates zero, gives by Stokes a Koszul--Dolbeault cocycle for
ordinary pullback. It represents the image under $\partial_m$
of our class. Indeed this differential intertwines the two actions, and
at each support point only the corresponding summand has a pole.
These poles determine the analytic class too, by vanishing on the
proper torus by GAGA and the Laurent calculation on a punctured
polydisc using Cartan B on the coordinate intersections.
Work on the complement with zero restored. Only the full
$l$-component contributes at zero.

Put $J=\det[\one,L]\ne0$ by Dirichlet, with first column all ones.
The pure $l$ coefficient is $(d-1)!J\prod_j(h_j\bar z_j)/S^d$.
After differentiation at $-x^\flat$ this gives
\[
       (-1)^d\Gamma(dm)J
       \frac{\prod_j(h_j\overline{x_j^\flat})^m}
                       {(\sum_j h_j|x_j^\flat|^2)^{dm}} .
\]
Sum over the slices and unfold each free unit orbit to $\R^r$,
initially with the regularizing factor $S^{-ds}$.
For $y_j'=h_j|x_j^\flat|^2/\sum h_i|x_i^\flat|^2$, the absolute
Jacobian to the log ratios $\log(y'_j/y'_d)$ is $|J|$,
and from simplex coordinates to these ratios it is $1/\prod y_j'$.
As $\prod h_j=1$, the extra factor is
$\prod_j(y'_j/|x_j^\flat|^2)^s$.
The simplex integral gives $\Gamma(m+s)^d/\Gamma(d(m+s))$.
Each full unit orbit contributes $w_K$ free orbits. This covers
$d=1$ with a point integral. At $s=0$ we obtain, with $H(A)$ the
normalized last lift $H_{d-1}$ and a fixed orientation sign,
\begin{equation}\label{eq:finite-jet}
 \frac{\pm1}{w_K}\sum_y \partial_m H(A)_y(0)
   =\jmath\left(\Gamma(m)^d\PolV_C
       \Big(\prod_j a_j\Big)^m
       \sum_{x\in K^\times/\OO_K^\times}
       \frac{\int A(x,y)\psi_C(x/y)\,d^\times y}{\PolN(x)^m}\right).
\end{equation}
When necessary take the continued value of the sum with extra
factor $|\Nm_{K/\Q}(x)|^{-s}$ at $s=0$. The other factors of $s$
are holomorphic and nonzero there.

For invariant $A$ use $m=n!$ and pass to the limit. Since
$(\prod_j\jmath(a_j)\Omega_j)^m\to1$, this proves
\eqref{eq:pole-units} for
$E(g\mid A)=\pm\PolJ(H_{d-1}(g\mid A))/w_K$.
The origin calculation gives \eqref{eq:pole-boundary}.
For arbitrary tests the bound loses at most $v_p(w_K)$.
For the invariant zero-row tests just used there is no loss.
Take the lifts along the free units invariant also under the torsion
units. Indeed $\mu(K)$ acts freely on $U_N$ for large $N$.
At each stage solve on orbit representatives and transport.
The next right side stays invariant since pullbacks commute. For $\zeta\in\mu(K)$ this gives
$\partial_m H_y(0)=(\det\zeta)^m\partial_m H_{\zeta y}(0)$, so
the $w_K$ limiting readings are equal. The sum is independent of
the lifts by the germ comparison, or directly by low-degree
exactness modulo ordinary differences.
Extend to arbitrary rows by first subtracting
$\one_{x=0} A(0,y)$ on the finite support, which leaves every
zero-row test unchanged.

\step{Measure and first term.}
Take a representative $\ra$ prime to $C$
for each ordinary ideal class. With $a_v=\Polord_v\ra$ and
$\ra^{\rm out}$ its part away from $B\cup C$, use the test
\[
 A_{\ra,\theta}=\theta(\ra^{\rm out})
 \prod_{v\notin B\cup C}\one_{\Polord_v x_v\ge-a_v}
 \prod_{v\in B}\theta_v(x_v)^{-1}\one_{\Polord_v x_v=-a_v}
 \prod_{w\in C}\theta_w(y_w)^{-1}.
\]
The strict factors are zero at zero. Principal reciprocity makes
the test invariant under units. On each finite quotient take the
universal group element for $\theta$ and sum
$E(u\mid A_{\ra,\theta})$ over the representatives, coefficientwise.
The sup norm of each integral group coefficient test is at most
one. Hence the coefficients are integral. They lie in our fixed $O$,
since the input polar classes, the integral lifts and the marked
origin expansions do. At a finite character insert
$\jmath(\alpha^{m/k}(\ra))$ in each summand of \eqref{eq:pole-units}
before taking the limit through $m=n!$. This factor tends to one
since $\ra$ avoids $C$. On grouping by $(x)\ra$ its strict valuations
vanish and the ideal varies freely subject to integrality outside
$C$ and these strict conditions. By the principal relation one gets
the outside character times the selected factors on $x/y_w$.
Thus summing valuations and inverting the unit gives $G_w$.
This gives the limit of the right side of \eqref{eq:katz-moment}
for $\lambda=\alpha^{m/k}\theta$. Finite Fourier inversion proves
independence and compatibility on all quotients. The omitted Euler
rule follows at once.

\step{All weights from the same germs.}
For fixed $\lambda$ use $A=A_{\ra,\lambda_f}$. Then
$uA=(\det u)^m A$. The same grouping of the sum in
\eqref{eq:finite-jet} gives the Hecke value and the stated
$G_w$ factors, with $\lambda_f$ replaced by $\lambda_f|\cdot|^s$
for continuation. Indeed on the strict shells the change contributes
$\prod_{v\in B}|\pi_v|^{s a_v}$, the outside ideal gives the
other fixed norm powers and $|\Nm(x)|^{-s}$ gives the principal
factor. Include $\Nm(\ra)^{-s}$ on each class sum, separately
regular at zero. This agrees for $\Re s$ large, hence at zero, where the
Hecke function is regular.

Approximate $\wh\lambda$ on the abelian group to precision $p^a$
by a locally constant function. Apply it linearly to the combined
group element of each universal ideal-class test. For large $N$
and fine common periods the resulting invariant test $A^0$ satisfies
$A^0(x,y)\equiv N_C(y)^{-m}\jmath(A(x,y))\bmod p^a$,
since the ideal avoids $C$. On the free units $I$ put
$\delta_I=\prod_{i\in I}\jmath(\det u_i)$, and write $H_I$ for
the unnormalized last lift. By its slice dependence,
\[
 H_I(A^0)_y\equiv N_C(y)^{-m}\delta_I^{-m}H_I(\jmath A)_y
                                     \pmod{p^a}.
\]
Indeed the input slice is $(\prod u_i)y$ and changes of
representative cost $O(p^{N-O(1)})$.
On an integral germ the isometry $\mathscr M_{s_y}$ has image
constant modulo $p^{N-O(1)}$: the regular coefficient in the
frame is an integral series in $\exp(\B z)-1$, with positive
degree $r$ in the exponential of valuation at least
$r(N-C)-v_p(r!)\ge N-C'$. Hence for $N$ sufficiently large,
\[
 \partial_m(\delta_I^{-m}H_I(\jmath A)_y)(0)\equiv
   \Big(\prod_j\jmath(a_j)\Omega_j\Big)^m
             \PolJ_{s_y}(H_I(A^0)_y)\pmod{p^a}
\]
since $\prod s_{y,j}=\prod(\jmath(a_j)\Omega_j)/N_C(y)$.
The left uses precisely the normalized lift of \eqref{eq:finite-jet}.
On the right the sum with the ordinary orientation and orbit factor
is the measure reading times the displayed power. The losses
are fixed for $\lambda$, including division by $w_K$.
Let $a\to\infty$ and cancel $\prod_j\jmath(a_j)^m$.
This proves \eqref{eq:katz-moment}.
For $m>2$ these moments are nonzero by absolute convergence and
the local formulas, and determine the measure by twisting by one
fixed avatar and using finite Fourier inversion.

For the Taylor calculation take finite quotients also of the
$\Z_p$ directions to precision at least $a$, arbitrarily deep
if necessary. Perform all shell, cup and differential identities
below in the group ring of the joint finite quotient \emph{before}
applying the linear map defined by arbitrary integral exponent
lifts on its basis. This map is multiplicative to the required
precision. Indeed the relation $(1+X)^{p^a}=1$ through degree $b$
holds modulo $p^{a-\lfloor\log_p(\max(1,b))\rfloor}$ by
$i\binom{p^a}{i}=p^a\binom{p^a-1}{i-1}$. Thus all coefficient
operations below have the asserted precision up to a fixed loss.

Order $B=(v_1,\ldots,v_{b+1})$ with $v_*$ last. Choose
$(t_i)=v_i^{h}$ for a fixed class exponent $h$.
Use representatives of $\mathrm{Cl}(\OO_{K,B})$ away from $B\cup C$,
multiplied by $\prod_i v_i^{-j_i}$, $0\le j_i<h$.
Each ordinary class now occurs
$h^{b+1}/|\langle\mathrm{Cl}(v_i)\rangle|$ times.
Sum over the $j_i$. The local strict tests become
$\vartheta_{v_i}^{-1}\one_{0\le\Polord_{v_i}<h}$.
For the directions $u,t_i$, retaining the outside and selected
factors in the test, the full action is the product of
$V_i(g)f(z)=\vartheta_{v_i}(g)f(gz)$ by principal reciprocity.
Use the Koszul differential for these actions and the cup rule
$(x\smile y)_I=\sum_{A\sqcup B'=I}\Polsig(A,B')x_A
(\prod_{i\in A}V(g_i))y_{B'}$, with $V$ on the second factor.
Leibniz follows from $V\otimes V-1=(V-1)\otimes V+1\otimes(V-1)$.
Put
\[
 H_i=\one_{\Polord_{v_i}\ge h},\quad
 A_i(g)=(V_i(g)-1)(\vartheta_{v_i}^{-1} H_i),\quad
 L_i=A_i-\partial H_i .
\]
Here $A_i$ is first formed off zero, then extended by zero.
It vanishes near zero, and is zero on all directions except $t_i$,
where it gives exactly the shell above. Both one-cochains are
closed. Each $L_i$ takes values in the augmentation ideal $I$ and
$L_i(g)(0)=1-\vartheta_{v_i}(g)$. Telescoping gives
\[
    \prod_i A_i=\prod_i L_i+
       \partial\sum_i(-1)^{i-1}L_1\cdots L_{i-1}H_i A_{i+1}\cdots A_{b+1}.
\]
Pair with the integral $w_K E$ by summing over ordered complementary subsets of the
directions with permutation signs, feeding the test on one subset
to $E$ on the other. On the left only the ordinary directions
remain for $E$. The first product on the right lies in $I^{b+1}$.
Moving the differential onto $w_K E$ gives the boundary in
\eqref{eq:pole-boundary} multiplied by $\pm w_K$.
Every summand except the last has zero origin row since an $A_i$
remains. The last contains $b$ factors in $I$. Modulo $I^{b+1}$
its origin row is constant because the prefixes, class factor and
angular character all augment to one. Subtract the zero-coset indicator
times the discrepancy from this constant. The correction and all
its translates pair into $I^{b+1}$ by integrality, so apply the
boundary to the corrected test. Its $b$ character differences and
the logarithm determinant give the Laplace expansion in
\eqref{eq:pole-lead} on $u,t_i$ after exponent evaluation.
The index in the full $B$-unit lattice equals the repetition number
by the ideal class sequence. Sum over $h_B$ representatives, then
cancel the index and $w_K$ in characteristic zero.
One can take
$c=\lfloor\log_p\max(1,b)\rfloor+v_p(w_K)+(b+1)v_p(h)$.
Indeed these are respectively the exponent loss, the norm bound
for $E$ and an upper bound for the index loss. A torsion error on changing unit basis has precision
$a-v_p(w_K)$. By the local lattice calculation of
Section~\ref{sec:reg}, every selected logarithm minor times
$\jmath(\PolV_C)$ has valuation at least
$\sum_{w\in C}v_p(\#\mu_{p^\infty}(K_w))\ge v_p(w_K)$,
so division by $w_K$ adds no loss to that error.
\end{proof}
\endgroup

\step{Katz normalization.}
We use $P_M=P_M^{\co\cup S}$ throughout, and its pushforward by
$[x]\mapsto\rho(x)[\delta(x)][a(x)]$ for $P^S$.
For comparison choose a CM parameter $\Delta_0$ positive imaginary
on the type with $\kappa_w=2\Delta_{0,w}$ a generator of the
absolute different at $w\in\Sigma$, by approximation in the
trace-zero line. Write $D_F=|\operatorname{disc} F|$,
$I_M=[\OO_M^\times:\OO_F^\times]$, $z_M=I_M/p^{v_p(I_M)}$.
For a modulus $\mathfrak C$ away from $p$ of support $S$ use
geometric Artin symbols, the translation of
\href{https://www.numdam.org/article/ASENS_1993_4_26_2_189_0.pdf\#page=42}
{Hida--Tilouine (5.5)}, the positive weights of (5.6a), and
the finite phase of (0.8). Use the marking of
\href{https://annals.math.princeton.edu/wp-content/uploads/annals-v172-n1-p02-p.pdf\#page=72}{Hida, p.~111 (3)}
with the \href{https://annals.math.princeton.edu/wp-content/uploads/annals-v172-n1-p02-p.pdf\#page=95}{correction on p.~134}~\cite{Hid10}.
In these conventions on the ray quotient
\[
 p^{-v_p(I_M)}\mu_{\rm HT}^{\rm geom}=
 z_M\jmath\left(\frac{\prod_{w\in\Sigma}q_w^{d_w/2}}
                         {\sqrt {D_F}}\right)[-\kappa]_\Sigma P_M .
\]
The scalar on the right is a unit since $M_w=F_v$ at each
chosen $w\mid v\mid p$. The index matters even at odd $p$.
For $F=\Q(\sqrt6)$ and $M=F(\sqrt{-3})$ the prime over $3$
splits since $-1/2$ is a square in $\Q_3$, but $\mu_3\subset M$
gives $3\mid I_M$. For the roots-of-unity correction see also
\href{https://www.math.snu.ac.kr/~dohyeongkim/2015-Transfer.pdf\#page=40}
{D.~Kim, \S\S3.8--3.9, especially p.~394}~\cite{Kim15}.

Indeed count ramified ideal values as zero. The tame factor is
$\prod_{\mathfrak l\mid\mathfrak C}(1-\lambda(\mathfrak l))$
even at conductor drops. For $w\in\Sigma$ the two printed Euler
factors use $\lambda(\bar w)$ and
$\lambda^*(\bar w)=q_w^{-1}\lambda_w(\pi_w)^{-1}$, the latter
zero if $\lambda_w$ is ramified. After omitting all $p$-factors,
these and the printed Gauss sum give the local shell formula
with phase $\psi_w(-x/\kappa_w)$ and additive ball of mass one,
namely $q_w^{d_w/2}\lambda_w(-\kappa_w)G_w(\lambda_w)$ by substitution.
For the period comparison use the CM lattice $\OO_M$ and
mark its multiplicative part by the inverse different of $F$
times $\kappa$. Write an algebraic invariant differential as
$\Omega_\infty dz=\Omega_p\omega_{\rm mark}$ in embedding coordinates.
Applying it to the unscaled tangent gives
$\Pi_M=N_C(\kappa)\jmath(\prod\Omega_\infty)/\prod\Omega_p$.
Thus the period factor
$(-1)^{md}(\prod\Omega_p/\jmath(\prod\Omega_\infty))^m$
changes the extra finite value into $\wh\lambda(-\kappa)$ after
extracting $\Pi_M^{-m}$. High weights suffice by uniqueness.
This comparison specifies the convention also where a cited
interpolation theorem has more restrictive hypotheses.

\section{Restoring rank with one ray}\label{sec:reg}
Throughout this section $K/M$ is finite abelian with group $H$.
We use the notation of Proposition~\ref{prop:poles}. Take $B$
above $B_M=\co\cup S$ with all ramification away from $p$
included below. Put $\ell=\log_p\wh\alpha$, using the high weight
character on $M$ and its restriction upstairs. It factors through
$\G$. Each $v\notin C$ is unramified for $\ell$ with
$e_v=\ell(\Fr_v)\ne0$. For a power of the prime downstairs use a
generator and its type norm, a $p$-adic unit with complex absolute
value different from one. Extension multiplies this logarithm by
the residue degree.

Put $U=\Q_p\otimes\OO_K^\times$, $V=\oplus_{w\in C}K_w$,
$V_0=\ker\Tr$ for the total trace. Let $f$ be the selected
logarithms, $u_0=1_V/\dim_{\Q_p}V$, $\pi=1-u_0\Tr$. Then $fU\subset V_0$
by the unit theorem. Dirichlet and the normal basis theorem give
$U\simeq V_0$ over $\Q_p[H]$, both a sum of $[F:\Q]$ regular
representations less one trivial representation. Thus
\[
      N_0=\ker f\simeq R_0=V_0/fU,\qquad r=\dim_{\Q_p}N_0 .
\]
In proportionality calculations with $Y\ell$ and finite
directions locally trivial at $p$, we can retain \emph{all}
strict rows $L_v$ and replace the selected rows by $\pi f$.
Indeed $kY\Tr f+\sum L_v=0$ by principal reciprocity, to the
working precision. This multiplies \eqref{eq:pole-lead}'s
determinant by $Y$ times a fixed nonzero scalar. For valuations
use the original determinant.

\step{Independent prescriptions.}
At finitely many new primes of $M$ split completely in $K$ we can
choose principal primes $w_i=(b_i)$ above them with $f(b_i)$
approximating any sufficiently small prescribed vectors of $V$.
We may at the same time realize linear functionals $\varphi_i$
on $U$ sufficiently small with sum zero, by a single ray on $M$
of order $p^n$, with full inertia at each of these primes and
locally trivial at prescribed old places including $p$. Its local
reading on global units $x$ at $g w_i$ is $\varphi_i(g^{-1}x)\bmod p^n$.

Use the full group $E=\OO_{K,S_E}^\times$ for a finite
$H$-stable set $S_E$ containing the supports of the old splitting
and class relations in Section~\ref{sec:rigidity}. This group is
saturated in $K^\times$ by valuations. Extend all functionals
along one splitting of the free quotient by ordinary units, so
their sum remains zero. Put $K^c=K(\mu_{p^\infty})$ and choose
$\sigma\in G_K$ with $a=v_p(\eps(\sigma)-1)<\infty$.
If $x\in E$ is a $p^n$-th power in $K^c$, its Kummer class descends
to the abelian cyclotomic group. Its cocycle satisfies
$(\eps(\sigma)-1)c(\tau)=(\eps(\tau)-1)c(\sigma)$.
Hence $p^a$ kills the class and $x^{p^a}\in E^{p^n}$. Hence finite Kummer duality
over $K^c$ gives every $p^a$ multiple of a functional on $E$
modulo $p^n$. Commuting these elements with $\sigma$ gives every
$p^{2a}$ multiple with all abelian data fixed.

Represent the desired ray class in $K$ by deep local units at $C$,
using inverse logarithms and the sign giving the desired generator.
Compensate the sum of traces at one opposite $p$-place. Thus the
Artin class fixes $K^c$ and the Hilbert class field. Start with
logarithms divided by $p^{2a}$ and raise a lift to that power.
This lift fixes the cyclotomic tower, so the resulting Kummer
readings are already multiples of $p^{2a}$ and can be adjusted
independently. Use Chebotarev
over $M$ in the finite ray, radical and cyclotomic data, with chosen
prolongations. This gives the principal primes and the indicated
generators to the prescribed precision. All the residue symbols sum to zero
on $E$, so the sum extends by taking the class representatives
to zero. The smallness bounds depend only on the fixed fields.

\begin{lemma}\label{lem:liftdefect}
For $r>0$ there is such a ray $\eta$ on $r+1$ primes with
all slopes $e_w$ there tending to a common nonzero value.
Let $Q$ denote all positions above them, or take $Q$ empty and
$\eta=0$ for $r=0$. Write $\mathcal D(Y,X)$ for the determinant
of \eqref{eq:pole-lead} at $B'=B\cup Q$ using $Y\ell+X\eta$.
Some fixed integer $a_0$ gives $\mathcal D(1,a_0)$ of bounded
valuation as $n\to\infty$, also in every intermediate field.
\end{lemma}
\begin{proof}
Choose an $H$-isomorphism $J:N_0\to R_0$, basis $x_i$ with dual
$x_i^*$ and lifts $v_i\in V_0$ of $Jx_i$. Put $v_0=0$.
At indices $0,\ldots,r$ prescribe
$f(b_i)\to c(u_0+v_i)$ and $\varphi_i|_{N_0}=c'x_i^*$ for $i>0$,
with $c,c'$ small fixed and nonzero. Use the negative sum of
the extensions at index zero. Then $e_w\to e'=-kc$ on $Q$.

At $Y=1$ retain all strict rows as above, using ordinary unit
columns, generators of fixed class powers of old primes and
$g b_i$ on new ones. The index is bounded by principality.
Remove the old valuation rows and columns, leaving
\[
 \begin{pmatrix} f|_U & B_Q \\ X A_Q & D_Q+X G_Q \end{pmatrix},
 \quad B_Q=(\pi f(gb_i))_{i,g},\quad
 D_Q=\diag(e_w),\quad A_Q=(\varphi_i g^{-1})_{i,g}.
\]
Here the lower right $X$ term reads the new columns.
On the kernel to cokernel the linear Schur term, up to sign, tends to
\[
 B_QD_Q^{-1}A_Q\longrightarrow
    \frac{cc'}{e'}\sum_{i>0,g}gJx_i\otimes x_i^*g^{-1}
                   =\frac{cc'|H|}{e'}J .
\]
Thus separating an invertible block of $f$, the first surviving
term has degree $r$. All higher coefficients are bounded, so take
$a_0$ a sufficiently large fixed power of $p$. Restriction to
subgroup invariants gives the same argument with orbit sums for
new columns. For zero defect $f$ is already invertible.
\end{proof}

\step{Comparing measures under induction.}
For $M\subseteq K\subseteq L$ with $L/M$ finite abelian use
common omissions containing all ramification away from $p$,
pulled back to each level. In the group ring of the lower level
one has, on taking moments,
\begin{equation}\label{eq:prodmeasure}
  P_L(\nu\circ\Nm_{L/K})
     =U\prod_{\beta\in\wh{\Gal(L/K)}}P_K(\beta\nu).
\end{equation}
Here $U$ is a constant $p$-unit. Indeed apply
\eqref{eq:katz-moment} at a fixed high weight with all finite
twists. The periods cancel by the diagonal tangent comparison,
and the incomplete Hecke factors by Artin formalism.
Write $G_w$ as in Section~\ref{sec:poles}. At a chosen local
extension $L_z/K_w$,
$\prod_\delta G_w(\omega\delta)/G_z(\omega\circ\Nm)$
over its characters is a constant independent of $\omega$ by
\href{https://publications.ias.edu/sites/default/files/Number20.pdf\#page=35}{Deligne, Theorem 4.1(3)--(4)}~\cite{DL}
applied to $(\omega\circ\Nm)-1$ and the induction law for local
$L$-factors. Indeed $G_w(\nu)\gamma_w(\nu)=\nu(-1)$ for the
positive Fourier transform with self-dual measure, by the shell
formulas. Take $\omega$ unramified with value $Z$ on a uniformizer.
Let $n,f$ be the degree and residue degree, $h_\delta$ the conductor,
$a=\sum_\delta h_\delta$, $b=f d_z-n d_w$. The $f$ unramified
Euler ratios cancel. With $\tau(\delta)$ the displayed primitive
sum in Section~\ref{sec:poles}, the local quotient is
\[
 C=q_w^{b/2-a}Z^{b-a}
     \prod_\delta\delta(\pi_w)^{-d_w-h_\delta}
     \prod_{h_\delta>0}\tau(\delta).
\]
Independence of $Z$ forces $b=a$. Pairing each character with
its inverse in the square gives $C^2=\prod_\delta\delta(-1)$.
The global $U$ is the product of $C^{-1}$ over all selected
extensions, since each local restriction occurs $[L:K]/n$ times.
Thus $U^4=1$, also at two.

\step{The arithmetic leading term.}
Restrict the tower and new cyclic character to $G_K$.
Use the strict determinant $D_K$ with allowed primes $C\cup B'$ and
strict set $B'$ at the trivial branch. Put $b'=|B'|-1$, and
specialize by $(1+Z)^{\ell+a_0\eta}$ through degree $b'$, modulo
$p^{n-\lfloor\log_p\max(1,b')\rfloor}$. The lower coefficients
vanish and for $n$ sufficiently large
\begin{equation}\label{eq:arithlead}
  v_p([Z^{b'}]D_K)=v_p\left(
       \frac{h_{B'}}{w_K}\jmath(\mathcal V_C)\mathcal D(1,a_0)\right).
\end{equation}
Here the class number after inverting $B$ is unchanged
since the added primes are principal.

To prove this write
\[
 U'=\Z_p\otimes\OO_{K,B'}^\times,\qquad
 V'=\prod_{w\in C}(\OO_w^\times)^{\wedge p},\qquad
 A'=\Z_p^{B'-\{v_*\}},\qquad f':U'\to V'.
\]
Write $\sigma:U'\to A'/p^n$ for the strict local rows at $(1,a_0)$.
Lift on a free complement and take zero on torsion, denoting the
result by $\tilde\sigma$. Torsion changes the lifts only modulo
$p^{n-O(1)}$ since global roots are fixed.
The lemma implies bounded cokernel lengths for $(f',\tilde\sigma)$
and $f'$, using the fixed logarithm lattices. Thus $\ker f'$ is free
of rank $b'$, since roots inject at a selected place.
At augmentation the representing module is $X\oplus A'$ with
\[
  0\to\coker f'\to X\to\mathrm{Cl}(\OO_{K,B'})\{p\}\to0
\]
by class field theory. Diagonalize the augmentation matrix over
$\Z_p$. Its $b'$ zero positions give the lower-degree vanishing.
Let $L_1$ be the first-order block in these positions. Put
$I=\Q_p/\Z_p$ and test lifting a functional on $A'$ with values
in $I[p^n]$ to one in
$I[p^n]\oplus ZI$, with $Z(x+Zy)=Zx$. This is a union of finite
targets. Nonzero diagonal equations can be solved by divisibility,
so the liftable subgroup has length $\ell_p\ker(L_1|I[p^n]^{b'})$.

Equivalently the lifted cocycle is $Zz_1$ for a homomorphism $z_1$
whose strict restrictions are the given primitives times the strict
local characters. By class field theory the only condition is
orthogonality to $\sigma(\ker f')$. Indeed extend the necessary
correcting functional from $f'(U')$ to $V'$ and then from the
local image to the whole abelian group using divisibility.
Consequently the length in question is
$\ell_p(A'/(\sigma(\ker f')+p^n A'))$.
For large $n$ this is $\ell_p(A'/\tilde\sigma(\ker f'))$ by bounded
elementary divisors, hence $v_p(\det L_1)$ at this precision.
Expanding the determinant gives $v_p(h_{B'})+
\ell_p\coker(f',\tilde\sigma)$. At $w\in C$ the logarithm determinant
on a free basis has valuation
$f_w d_w/2+f_w+v_p(\#\mu_{p^\infty}(K_w))$ by comparing deep units
to their maximal-ideal powers and using the discriminant.
Adding target torsion and subtracting source torsion in the cokernel
length gives \eqref{eq:arithlead}.

\begin{corollary}\label{cor:units}
If $D_\rho\mid P_{\rho^v}$ for every datum with finite labels
and one fixed prime-to-$p$ power automorphism $v$, all these
quotients are units. Only the displayed character is changed.
\end{corollary}
\begin{proof}
It suffices to treat $K=M_\rho$, of degree prime to $p$, and
the ray of Lemma~\ref{lem:liftdefect}, retaining its label integrally.
Shapiro on the fiber of restriction identifies the upstairs strict
module with the direct sum of the twists of the downstairs module
by $\beta\in\wh H$. Indeed global and local Shapiro respect restriction,
and coinduction splits since $|H|$ is a unit. Thus the determinants
multiply, and $\beta\mapsto\beta^v$ permutes all the factors of the
analytic induction identity. By \eqref{eq:prodmeasure} the upstairs analytic and
arithmetic leading coefficients in \eqref{eq:pole-lead} and
\eqref{eq:arithlead} have equal bounded valuation. In particular,
in the products of $P_{\beta^v}=D_\beta W_\beta$ with all these new
labels, the product of the constant terms of the $W_\beta$ must
be a unit. Here use $Y=Z$, $X=(1+Z)^{a_0}-1$ in the finite calculation, so
the leading homogeneous term specializes as in \eqref{eq:arithlead}.
The conclusion holds modulo arbitrarily high precision since
the lower arithmetic terms vanish and the analytic error tends to
zero. Each quotient is therefore a unit. Augment the new rays
and cancel the common nonzero Euler factors. At any other fixed
set of labels, augmentation detects units in the local group
ring, and gives the same unit quotient by the same cancellation.
\end{proof}

\section{The leading polynomial over a cyclic field}\label{sec:lead}
We work with countably many fixed finite characters, fields,
subgroups and monomials. Pass to a diagonal subsequence with
convergent arithmetic entries, bounded in fixed local fields per
test. Clear fixed denominators on fractional columns. To compare
analytic coefficients without assuming local compactness, take
the countable ring of bounded sequences generated by all entries,
their specified arithmetic limits as constants and the fixed
scalars. Pass to a further subsequence on which every element's
absolute values converge. Sequences tending to zero form a prime
ideal by multiplicativity. Use the fraction field of this quotient
for orders and initial forms. A bounded sequence equal there to a constant converges to it
along this final subsequence. The same holds for ratios with
denominators bounded away from zero on the subsequence. Operations
in fixed degrees respect the quotient by Section~\ref{sec:poles}.

Let the base $L$ be $M$ or a fixed finite abelian extension of $M$.
Use the places and type induced from $M$. Take a nontrivial finite
character $\alpha_0$ of $L$ whose cyclic field $K$ is abelian over
$M$. Let $H=\Gal(K/L)$ and let $\mathcal P$ index the generators
of its character group. The old strict set $B$ on $L$ includes
all ramification outside the selected places. Suppose
$\alpha_0$ is nontrivial on every strict decomposition group and
$P_L^B(\chi)\ne0$ for each $\chi\in\mathcal P$.

Take a fixed number $j$ of varying main positions $l_i$ of $L$,
split in $K$, with $e_{l_i}\to0$. At position $i$ use a ray
variable $T_{\pi(i)}$ of growing order with inertia reading one
on a chosen tame generator. The indices may repeat. Other main
rays are locally trivial there. For $j>0$ take a common ray $W$
unramified at these positions, reading one on each Frobenius.
Optionally take a ray $U$ reading one at a single position $i_*$
and zero at the others, also unramified there. Each companion
ray uses one extra place of $L$, or boundedly many under
base change. All finite directions have growing orders. Require nontrivial $\alpha_0$ there, slopes
bounded away from zero and no other new ramification. All rays
are locally trivial at $p$ and $B$. Fix the numbers and Frobenius
elements of companion places on a subsequence in each fixed cyclic
extension. Write $E_*$ for the diagonal matrix unit at $i_*$,
or zero if absent.

Write $F_\chi$ for the degree $j$ homogeneous part of $P_L$
at $\chi$ with these omissions and rays, divided by its $W^j$
coefficient and then evaluated at $W=1$. Use the local restriction
$\eta_i$ of its main ray at a chosen $w_i\mid l_i$, including the
uniformizer reading. Use $g x=\chi(g)x$ on a $\chi$-component.

\begin{proposition}\label{prop:product-polynomial}
On each $\chi$-component the selected logarithms of ordinary units
give an isomorphism to the selected local vector space. Let
$s_i^\chi$ be the $\chi$-component of a unit away from the orbit
of $w_i$, in the multiplicative group tensored with the coefficient
field, with valuation one at $w_i$ and selected logarithms zero.
It exists and is unique. With $A(\chi)_{it}=
\lim\eta_i(\Art_{w_i}s_t^\chi)$ one has in this comparison field
\[
 \prod_{\chi\in\mathcal P}F_\chi(T,U)=
 \prod_{\chi\in\mathcal P}\det\big(I+U E_*+\diag(T_{\pi(i)})A(\chi)\big).
\]
All lower degrees tend to zero.
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:liftdefect} to $K/L$ after making all these
choices, requiring the resulting ray $X$ locally trivial at all
preceding places. Its proof uses only a totally imaginary base,
the induced logarithm and the regular representation calculation
with $[L:\Q]/2$ copies. Use $Y$ for the logarithmic direction.
Let $Q$ be the set of new primes for $X$, $m=|Q|$ on $L$.

For each subgroup $J\le\wh H$ use the corresponding field $K_J$
of degree $|J|$ over $L$. By \eqref{eq:prodmeasure} and
\eqref{eq:pole-lead} the product over $J$ has initial form the
strict logarithm determinant for $K_J$ up to nonzero scalar.
Indeed put $T=U=0$ in that determinant. Every row over $l_i$
gives $W$ times valuation. Extract $W^{j|J|}$ first, then
set $W=0$ in the remaining determinant. Each companion row supplies a nonzero
multiple of $Y$ times valuation. This leaves the nonzero determinant
of Lemma~\ref{lem:liftdefect}. Class numbers and lattice indices
have bounded valuation using generators of fixed class powers
for all new columns, whose logarithms are bounded at selected
places.

On $K$ retain all strict rows and omit the trace coordinate as
in Section~\ref{sec:reg}. The additional $Y$ occurs once in every
intermediate field. The matrix is equivariant, splitting valuation
columns by averaging over $H$. Restriction to subgroup invariants
gives the corresponding matrix up to fixed invertible changes,
since logarithms lift by inclusion, valuations by ramification
index and local reciprocity by local degree, also above $p$.
Thus each leading product times $Y$ factors into character blocks
for $\chi\in J$ up to scalar.

M\"obius inversion on cyclic subgroups leaves just the generators.
The extra $Y$ cancels since $|H|>1$. Each primitive block has
degree $m+j$ since old and companion strict positions have no
primitive component, whereas main and restoring positions split.
For the orders $a_\chi$ of the analytic factors before deleting $Q$,
\[
    \sum_{\chi\in\mathcal P}a_\chi=(m+j)|\mathcal P|,
            \qquad a_\chi\le m+j .
\]
Indeed at $X=T=U=0$ Euler deletion for each generating $\chi$
gives a nonzero $Y^m W^j$ coefficient by the nonzero slopes on
$Q$ and nonzero companion constants. Thus every bound is attained. Each primitive arithmetic
block therefore remains nonzero there. Its strict rows read only
valuations, proving invertibility on ordinary units.

Put just $X=0$. In each primitive block and each analytic factor
the positions of $Q$ give the same Euler linear forms up to signs,
with nonzero $Y$ slopes, since all earlier rays are unramified on
$Q$. Cancel them before setting $Y=0$. Eliminate the selected
logarithms using the invertible unit block. The remaining columns
are $s_i^\chi$, obtained from $(\sum_g\chi(g)^{-1}g b_i)/h$ in
additive notation for $w_i^h=(b_i)$ by the unique unit correction.
This gives the asserted matrix with $W I$ in place of $I$.
At $T=0$ the analytic homogeneous term by Euler deletion is
\[
 (-1)^j P_L^B(\chi)
       \prod_{q\ {\rm companion}}(1-\chi(\Fr_q))
              \det(W I+U E_*) .
\]
The scalar stabilizes and is nonzero. This proves the formula
and the vanishing of lower degrees by normalization.
\end{proof}

\section{Reciprocity for the first derivatives}\label{sec:response}

Work on a fixed finite label, keeping the free tower until
specialization. Let $\xi$ be a point of this branch with values in a
finite coefficient DVR $O_\xi$, possibly of infinite order, with
$d_\xi=D(\xi)\ne0$. Put $\xi^\dagger=\eps/\xi$.
Take new primes $l_i$ and single-place rays $\eta_i$ of increasing
$p$-power order as in the coefficient test, allowing arbitrary
residue degrees. We need only that the rays have full inertia,
and that the two old actions at these primes are trivial modulo
$p^N$ with $N\to\infty$ within the available ray precision.
Choose common roots of unity and normalize tame inertia $\tau_i$
by its action on a root of a uniformizer, rescaling each ray separately
by a unit to have $\eta_i(\tau_i)=1$.
Use geometric Frobenius lifts $\Fr_i$.

\begin{lemma}\label{lem:response}
At each $l_i$ there are cocycles $z_i,z_i^\dagger$ for the two old
actions, strict at the respective old places, unramified outside
$pS,l_i$, reading one on $\tau_i$. They are taken modulo $p^N$
in fixed fractional lattices. Normalize one old primitive on each
side to zero. Then the cocycles are unique up to $o(1)$.
One has the reciprocity formula
\[
             z_i(\Fr_j)=z_j^\dagger(\Fr_i)+o(1)\qquad(i\ne j).
\]
If the rays are locally trivial at each other's places, the new
strict determinant at $\xi$, normalized at augmentation as in
Section~\ref{sec:rigidity}, has just the mixed term modulo
$(p^N,T_1^2,\ldots,T_r^2)$ for $r$ new primes, and
\begin{equation}\label{eq:response}
 \frac{[\prod_i T_i]D_{\rm new}(\xi)}{d_\xi}
  =\det\left(z_j(\Fr_i)-\delta_{ij}\eta_j(\Fr_i)\right)_{i,j}+o(1).
\end{equation}
Here $o(1)$ denotes errors tending to zero in $p$-adic norm.
\end{lemma}
\begin{proof}
Before specializing, work over $O_\xi[[\G]]$, with the chosen
values of the old finite labels. The old determinant and each
$1-\Theta(\Fr_i)$ are regular, by the hypothesis and infinite
cyclotomic Frobenius. Lift the old generators by the same
combinations of actual cocycle values and old primitives, choosing
lifts of group elements. Adjoin the new primitives. These generate
by Nakayama. A square presentation exists for these
generators by cancelling redundancies and restoring unit blocks.
We can take its augmentation and final rows to be respectively
\[
    \begin{pmatrix}B&0\\ Z&\diag(1-\Theta(\Fr_i))\end{pmatrix}
    \quad\text{and the actual new Frobenius relations}.
\]
Indeed the displayed rows are a basis of the augmented relations
by regularity. The same number of generators is again a basis.
Lift this change and then substitute the actual final relations,
a change invertible by augmentation. The normalization is thus
unchanged, since the Euler product can be cancelled in this domain.

Represent the cocycle values and old primitives by continuous
rows reducing to old rows without new coordinates. Use successive
finite coset representatives for compact module surjections,
correcting inside the augmentation ideal. Every group, old strict
and new inertia equation has its coefficients on the final
relations in the new augmentation ideal. Indeed the last columns
at augmentation are the regular Euler factors.

Specialize at $\xi$ modulo $(p^N,T_i^2\ (1\le i\le r))$,
with mutually trivial rays or a single prime. The column of $b_j$
is divisible by $T_j$. Indeed when $T_j=0$ sending $b_j$ to one
and all other primitives and cocycle values to zero is a solution.
Write its linear part as $T_j\binom{C_j}{F_j}$, forming matrices
$C,F$ by columns. The only surviving term uses every linear column
once. With $d=d_\xi$ the polynomial block identity gives
\[
 d^{r-1}[\prod_iT_i]D_{\rm new}(\xi)=
 d^{r-1}\det\begin{pmatrix}B_\xi&C\\Z_\xi&F\end{pmatrix}
 =\det G,\qquad G=dF-Z_\xi\operatorname{adj}(B_\xi)C .
\]
Now keep only first order in $T_j$. Pair rows with
$\binom{-T_j\operatorname{adj}(B_\xi)C_j}{d e_j}$.
The first rows give zero and the last give $T_jG_j$, so all the
indicated equations hold exactly by the augmentation observation.
The cocycle row has zero constant pairing. Its linear coefficient
$a_j$ is an old-action cocycle with inertia $d$ at $j$ and zero
at the other new primes. Thus
$G_{ij}=a_j(\Fr_i)-d\delta_{ij}\eta_j(\Fr_i)$.
Take $z_j=a_j/d$ in $d^{-1}O_\xi/p^N d^{-1}O_\xi$.
Divide the identity by $d^r$ after lifting to obtain
\eqref{eq:response} with loss $r v_p(d)$. Differences of solutions descend to the old
problem, hence are killed by $d$, so one may use the single-prime
choices with only fixed precision loss.

For $\xi^\dagger$ apply the same single-prime construction with
old strict set $\Sigma$, allowing ramification at $S$.
Add the new prime as strict on this side too, with the same ray.
Only the old matrices are transposes. The square presentation
argument only uses balance. Pair $z_i$ with $z_j^\dagger$, clearing
the fixed denominators, by the cup product into the cyclotomic
twist. Old places give zero by complementary strictness.
At the two new places one class is unramified. The local invariants
are, up to the same sign, $z_j^\dagger(\Fr_i)$ and $-z_i(\Fr_j)$.
Indeed the normalized inertia reading is that of the uniformizer
Kummer class, which pairs with an unramified class by evaluation on
Frobenius. This uses only mixed pairings, also at two. Global
reciprocity gives the asserted equality.
\end{proof}

\step{Identifying the matrix.}
For a generator $\chi$ as in Proposition~\ref{prop:product-polynomial},
$d_\chi\ne0$. Indeed a cocycle restricts on $M_\chi$ to an equivariant
homomorphism, zero on the old strict groups. Its selected unit
values vanish by the isomorphism for ordinary units in that proposition.
It factors through a finite class group, hence vanishes. Average on
the remaining finite group and use local nontriviality for uniqueness
of primitives. At such finite angles
\begin{equation}\label{eq:readA}
 z_j(\Fr_i)-\delta_{ij}\eta_j(\Fr_i)=-A(\chi)_{ji}+o(1).
\end{equation}
Indeed apply the principal relation to $s_i^\chi$ on $M_\chi$ at
finite precision. Its selected logarithms vanish. The orbit over
$j$ contributes its unit reading in addition to the Frobenius
term above $i$. For $i=j$ this subtracts the uniformizer value of
the ray, using its local Artin lift for $\Fr_i$. Conjugate terms
are equal since the character on the valuation column cancels
the one on the cocycle. The field degree, local torsion and
column denominators cost only fixed precision. This identity
uses the single-prime cocycles even when the different rays have
nonzero cross readings.

\section{Reading a character from two edges}\label{sec:marking}
First use Proposition~\ref{prop:product-polynomial} with $j=0$
on $M$. This gives the required unit isomorphism at every retained
finite angle \emph{before} making any prescription with cocycles.

Take centers from simultaneous coefficient tests, at least two by
repeating a test with a disjoint subsequence. Use mutually locally
trivial rays and the inertia convention of Section~\ref{sec:response}
to a common growing precision $n$. Add main primes called markers.
For each marker take $h_i\in G_M$ with $e_i=\eps(h_i)$ nontorsion.
Choose integers $s_i\equiv e_i\bmod p^n$, put
$R_i(X)=(X-1)(X-s_i)$ and use
\[
 R_{ij}(X)=\sum_d c_{ijd}X^d=
 \begin{cases}
  (X+1)R_i(X),&j=2,\\
  R_i(X),&j\ne2 .
 \end{cases}
 \qquad
 \Fr_i\ \text{targets}\ 
     \prod_{\text{centers }j}\prod_d h_i^d\tau_j^{c_{ijd}}h_i^{-d}.
\]
The two roots ensure respectively triviality on all abelian data
and on $p^n$th roots of base elements. Take the centers and their
two sets of cocycles first. Record both in a common finite normal
quotient for Chebotarev. Enumerate the fixed finite characters
and treat an increasing initial list to increasing precision,
since denominator losses are fixed per character. Each marker
ray of order $p^n$ can be taken trivial at the old places and
all earlier main primes. The earlier rays are trivial there by
the abelian condition. Add one common companion as specified below.

Fix an old $\alpha_0$ as in Section~\ref{sec:lead}, with
$\alpha_0(h_i)^2\ne1$ for each $i$. For a generator $\chi$ let
$x=\chi(h_i)$, and now use $s_i=e_i$ in the polynomials.
By \eqref{eq:readA} and Lemma~\ref{lem:response},
\begin{equation}\label{eq:edge-read}
      -A_{ji}=R_{ij}(x),\qquad -A_{ij}=R_{ij}(e_i/x).
\end{equation}
Indeed these are the readings at $\Fr_i$ of the cocycle and its
dual with inertia one at $j$. The inertia acts trivially and
conjugation multiplies the reading by the respective character.

Write $b_j,b_{ji}$ for coefficients of $T_j,T_jT_i$ respectively
in $f_\chi=\det(I+\diag(T)A(\chi))$. Each center is joined to
every marker by a nonzero edge product
$\Delta_{ji}=b_j b_i-b_{ji}=A_{ji}A_{ij}$. Thus every variable
occurs and $f_\chi$ is absolutely irreducible. It is multiaffine,
so a factorization partitions the variables, forcing all edge
products across parts to vanish.

Each analytic $F_\chi(T)$ is also multiaffine. Before $W=1$,
retain only a subset $J$ of main variables. Euler deletion gives
a factor $(-W)^{j-|J|}$ since all other main rays are locally
trivial at the deleted primes. Thus monomials supported on $J$
have $T$ degree at most $|J|$. By unique factorization each
$F_\chi$ can contain at most one determinant, hence exactly one
by counting and normalization. In particular $F_{\alpha_0}$ matches
a single generator $\chi$ for which all readings are
\begin{equation}\label{eq:torsionreading}
    S_i=\Delta_{2i}/\Delta_{1i}-1-e_i
          =\chi(h_i)+e_i/\chi(h_i).
\end{equation}
Indeed the ratio is $(1+x)(1+e_i/x)$ by \eqref{eq:edge-read}.
As each matched determinant has constant-field coefficients in
the comparison field, the corresponding analytic coefficients
converge in $\C_p$.

\section{Labelling the factors}\label{sec:labels}
\begingroup
\newcommand{\laX}{\mathcal X}
\newcommand{\laL}{\mathcal L}
\newcommand{\laR}{O[[\G]]}
Write $\laX(g)=[a(g)]$ and
$\eps=\omega\eps_0\langle\eps\rangle$, with $\omega$ of order
prime to $p$, $\eps_0$ of finite $p$-power order and
$\langle\eps\rangle$ torsion free through $\G$. At two put the
sign in $\eps_0$. Use a common subsequence as in Section~\ref{sec:lead}.

\begin{proposition}\label{prop:labels}
Fix a finite list of old characters $\lambda=\rho\beta$ on $M$,
with $\rho$ of order prime to $p$ and $\beta$ of $p$-power order.
For the simultaneous batches of Section~\ref{sec:marking}, with
the choices below, there are an integer $u$ prime to all the orders
of the $\rho$ and a nonzero $H_0\in O[[\G]]$ such that
\begin{equation}\label{eq:labelled}
       F_{\rho\beta\nu}(T)=
       \det\big(I+\diag(T) A(\rho^u\beta\nu)\big)
\end{equation}
for every character on the list and every finite character $\nu$
of $\G$ with $H_0(\nu)\ne0$. These $\nu$ detect identities between
bounded series. In particular the same
choice works for all the centers and all finite labels on the list.
We allow fixed extra common omissions during the proof.
\end{proposition}

\begin{proof}
\step{Choices before taking the main primes.}
First include every place away from $p$ dividing the absolute
different of $M$ among the common old omissions. All new rays
must be locally trivial there.
Take a common multiple $D>1$ of the orders of the $\lambda$, including
their $p$-parts. At a fresh degree-one split prime $s$ outside the old data choose a
single-place ray character $\delta$ of order $D$, of that order on
inertia and trivial on all old local groups above $p$ and in $S$.
Use the ray construction in Section~\ref{sec:rigidity} with
$D$th roots and include $s$ in the common omissions.
For each listed $\lambda$ put $K_\lambda=M_{\lambda/\delta}$,
$G_\lambda=\Gal(K_\lambda/M)$. This extension is totally ramified of degree $D$ at $s$. Hence
$K_\lambda\cap M_{\lambda\nu}=M$ for \emph{every} $\nu$ above,
since $\lambda\nu$ is unramified at $s$. Thus $\lambda\nu$ and $\delta\nu$
restrict to the same character, of order $\operatorname{ord}(\lambda\nu)$. 

Let $\laL$ be the finite group generated by the list, $\delta$,
$\omega$ and $\eps_0$. Use both types $\Sigma,\co$ and all of
$\laL$ in the downstairs comparisons. Choose the $h_i$ so their
images topologically generate the joint image of
$(a,(\lambda)_{\lambda\in\laL})$. Require
$e_i=\eps(h_i)$ nontorsion and put $a_i=a(h_i)$. Start with
one element of infinite cyclotomic image and multiply each further
generator by a suitable power of it. Use this common
list of markers. Take all the new single-place rays locally trivial
at the enlarged old set and avoid the absolute different.

In $G_{M'}$ for $M'$ the compositum cut out by $\laL$ take
$\eps(v)=1$, $\ell(v)\ne0$, $\eps(k)\ne1$. This is possible
by openness and the different restrictions of the two logarithms
to local units above $p$. For $t_n\equiv\eps(k)\bmod p^n$ the element
$y_n=k v k^{-1}v^{-t_n}$ fixes all $p^n$th roots of elements of $M'$.
For the companion target $y_n$ times a product of main inertias.
Write each main prime as a principal ideal times class representatives
avoiding the batch. Those principal elements have identity valuation
matrix at the main primes, hence inertia adjusts their $p^n$th
roots independently. Thus the companion ray can read one at every
main Frobenius with the old conditions unchanged. Its prime splits
on $M'$ and its limiting free image $\gamma=(1-\eps(k))a(v)$ in additive coordinates
has nonzero slope for both types, since the two weight logarithms
sum to a multiple of $\log_p\eps$.

\step{The finite characters used.}
Discard the zero set of a single nonzero product $H_0$ as follows.
For each $\lambda\in\laL$ require $\lambda\nu$ nontrivial on every
old local group, $(\lambda\nu)(h_i)^2\ne1$ for each marker and
$\nu(\gamma)\ne1$.
Impose also the local conditions after restriction to each
$K_\lambda$ in the construction. These exclude zeros of finitely
many nonzero group differences. Indeed even after finite extension
each relevant decomposition group has nonzero cyclotomic image.
Require further
\[
          P_M^B(\lambda\nu^t)\ne0\qquad
            (\lambda\in\laL,\ t\in\Z_p^\times)
\]
for both types, with their respective old omissions. Each fixed
branch is a nonzero series by \eqref{eq:katz-moment} at high weight.
Finitely many $t$ suffice by conjugacy. Over the fixed coefficient
field enlarged by all old values, Galois has open image on $p$-power
roots since the cyclotomic degrees are unbounded and totally ramified
over the completed maximal unramified field. This argument applies
to local exclusions too. Every generator can be taken with exponent
prime to $p$, and every character of $G_\lambda$ belongs to $\laL$.
Thus \eqref{eq:prodmeasure} gives upstairs nonvanishing as well. 
We record a convergence refinement of detection. For bounded
series $V_n\in\laR$ whose values converge at every retained $\nu$,
the values of $H_0 V_n$ converge at all finite $\nu$. Invert on
each fixed finite quotient of $\G$. Its denominator is fixed,
and the kernels for $\G/p^a\G$ lie in $\m^{a+1}$. Hence $H_0V_n$
is Cauchy in $\laR$. So is $V_n$, by additivity of maximal ideal
order. In particular vanishing at retained angles detects zero.

For $\lambda=\rho\beta\in\laL$ take the new coefficients at
$\lambda\laX$ before specialization. For degrees up to the number
of main primes, Proposition~\ref{prop:product-polynomial} and the
matching in Section~\ref{sec:marking} give convergence of individual
factors at every retained angle, including their pure $W$ coefficients,
hence in $\laR$. The lower degrees tend to zero. Dividing
by the nonzero pure $W$ coefficient gives $F_{\lambda\nu}$
meromorphically in the old variables. Thus \eqref{eq:torsionreading}
gives simultaneous $S_i\in\Frac(\laR)$. At each retained $\nu$
they read one matched character $\rho^{u_\nu}(\beta\nu)^{b_\nu}$,
with $b_\nu\in\Z_p^\times$ and $(u_\nu,\operatorname{ord}\rho)=1$.

\step{A group-like root.}
Fix $i$, set $S=S_i$, $e=e_i$ and choose an integer $a>1$
in the open cyclotomic image over $\Frac O$, congruent to one
modulo all fixed character orders. Put $\psi_a([x])=[x]^a$.
The corresponding Galois action sends $H_0(\nu)$ to
$H_0(\nu^a)$, preserving the retained angles. There $S=z+e/z$
with $z$ torsion, so $\psi_a S=z^a+e z^{-a}$ since it fixes $e$. Reduce
$T^a+eT^{-a}=A(S)T+B(S)$ modulo $T^2-ST+e$. Then
\[
 A(S)=(1-e^{1-a})\frac{z^a-(e/z)^a}{z-e/z}\ne0.
\]
Thus $Z_i=(\psi_a S-B(S))/A(S)$ reads $z$ at every retained
angle. By detection $\psi_a Z_i=Z_i^a$.
The local automorphism $\psi_a$ preserves maximal ideal order.
In the regular local UFD $\laR$ compare reduced numerators and
denominators. Each order equals $a$ times itself, so $Z_i$ is a
unit. Put $c_i=Z_i(1)$, a root of unity. In logarithmic coordinates
$\log(Z_i(\exp t)/c_i)$ scales by $a$ under $t\mapsto at$, hence
is linear. Thus $Z_i/c_i$ is group-like. In each finite group ring
its coefficients are orthogonal idempotents summing to one. Hence
\begin{equation}\label{eq:power-law}
       Z_i=c_i[\gamma_i],\qquad S_i=Z_i+e_i/Z_i .
\end{equation}

Fix a retained $\nu_0$. On $\nu_n=\nu_0\zeta_{p^n}^w$ for any
nonzero $w:\G\to\Z_p$, all large $n$ are retained. Indeed $H_0$
on this line has nonzero constant term, and at high primitive roots
the first coefficient of minimum valuation dominates. Since each
match is a generator, the order of $Z_i(\nu_n)$ is bounded precisely
when $w(a_i)=0$. Thus $w(\gamma_i)=0$ precisely then, and
$\gamma_i\in\Q_p^\times a_i$.

\step{Reflection at weight one.}
Write $P,P_Q$ for the old and enlarged elements at
$\lambda\laX$ for $\Sigma$, where $Q$ consists of the main primes
and the companion on $M$. Write $P',P'_Q$ for $\co$ at
$\eps/(\lambda\laX)$, inverting all new labels as well.
We claim equality of the normalized leading polynomials, with this
substitution on the old variables. To prove it choose a character
$\lambda_1$ of type $\Sigma$ whose avatar factors through $\G$.
Take principal-unit $k$th roots of the values of $\wh\alpha$ on a
free basis and extend continuously. Removing the first powers of the
selected local norms from this avatar gives the finite part of an
idele character whose $k$th power there is $\alpha_f$. It is
smooth since its image on compact units is finite. The principal relation gives the required Hecke character,
unramified outside $p$. Its reflection $|\cdot|_M/\lambda_1$
has the opposite type and avatar $\eps/\wh\lambda_1$.

For each $v\in Q$ let $H_v$ be its cyclic label of order $p^{n_v}$,
$\Theta$ the total character including the new labels,
$A_v=\Theta(\Art_v\pi_v)$, and put
\[
        G_v=A_v\sum_{z\in k_v^\times}
                  \Theta(\Art_v z)^{-1}\psi_v(z/\pi_v)
\]
with a fixed global trace phase, transported by $\jmath$.
These are integral elements. On characters nontrivial in each
$H_v$ we have
\begin{equation}\label{eq:reflect}
                    P_Q P'=P P'_Q\prod_{v\in Q}G_v .
\end{equation}
Indeed specialize $\laX$ to $\wh\lambda_1$ times any finite
character and use \eqref{eq:katz-moment} at weight one for both
types. By
\href{https://sites.math.rutgers.edu/~alexk/2023S572/Tate1950.pdf}
{Tate's local and global functional equations, \S\S2.4 and 4.4}~\cite{Tate},
a partial Hecke value equals its reflected value times the
$\gamma$-factors at omitted places and infinity. Use these
identities with and without $Q$ and cross multiply. The old local characters and period factors are
unchanged by the new rays. Each new character has conductor exponent
one, and Fourier transformation of its inverse unit character on
the unit shell gives $G_v$. Only the shell of valuation $-1$
remains, and the factor $q_v^{-1}$ from additive volume cancels
the dual absolute value $q_v$. This uses $q_v=\#k_v$ also at an
inert center. Zeros of central values require no cancellation.
Finite Fourier inversion after the old weight translation proves
\eqref{eq:reflect} on the stated new characters over the old ring.

In the full ring the difference in \eqref{eq:reflect} lies in the
sum of the ideals generated by $N_v=\sum_{g\in H_v}[g]$. Indeed
the quotient is the tensor product of the single-label quotients,
each free since the norm spans a primitive line. It therefore suffices to check after inverting $p$ and
splitting. For an additive generator $1$ of $H_v$ the coefficient of
$([1]-1)^j$ in $N_v$ is
$\binom{p^{n_v}}{j+1}$, divisible to precision at least
$n_v-v_p(j+1)$. Multipliers of $N_v$ may be augmented in its
own slot. Hence the error vanishes in every fixed new degree in
the limit. This step takes place before any leading coefficient
is divided out.

Both sides have vanishing lower terms. Each $G_v$ at augmentation
is $-A_v$ at augmentation, a unit. Inversion negates all the
linear variables, including $W$. Taking the first homogeneous
terms of \eqref{eq:reflect} and normalizing by the pure $W$ term
before setting $W=1$ proves the claim. In particular the two $S_i$ agree.
On the opposite side of \eqref{eq:power-law} use finite label
$(\omega/\rho)(\eps_0/\beta)$ and free variable
$\langle\eps\rangle\laX^{-1}$. Its root must be $Z_i$ or $e_i/Z_i$.
Its augmentation is nontorsion by parallelism to $a_i$.
Thus it is $e_i/Z_i$. Comparing group elements then taking logarithms
of constants gives $\log\langle\eps\rangle(\gamma_i)=\log e_i$,
so $\gamma_i=a_i$.

At $\nu_0$ the prime-to-$p$ parts of all $c_i$ read a single
$\rho^{u_*}$. For each $i$ take $w(a_i)=0$, $w(a_j)\ne0$ for some
$j$, possible since the $a_j$ span rank at least two. At $h_j$,
$\nu_n(a_j)^{b_{\nu_n}-1}$ has bounded order by the formula for
$Z_j$, so $b_{\nu_n}\to1$. The reading at $h_i$ now gives
$c_i=\rho^{u_*}(h_i)\beta(h_i)$. This fixes the matched character
on the joint generators, including its sign at two.

\step{A single diagonal entry identifies the restriction.}
For a listed $\lambda$ put $K=K_\lambda$, $G=G_\lambda$,
$\alpha_0=\lambda\nu$ at a retained angle. All main primes
and the companion eventually split in $K$. Apply
Proposition~\ref{prop:product-polynomial} over $K$ to
$\widetilde\alpha=\alpha_0|_{G_K}$. Pull back every ray by norm,
using the \emph{same} $T_i$ on all positions over main prime $i$.
Add the optional $U$ at one position $(i_*,1)$ only. Indeed
over $K$ the construction of the companion using $y_n$ works
unchanged. Adjust by inertia at that single position to prescribe
its reading one and all other readings zero. The new supporting
prime splits on $M'$ and has limiting free image $\gamma$.

Fix an upstairs generator $\widetilde\alpha^v$ with $p\nmid v$.
Since $\Gal(KM_{\alpha_0}/M)=G\times\Gal(M_{\alpha_0}/M)$,
choose $G$-translates of fixed lifts to index the upper positions.
The matrix at $U=0$ is $G$-equivariant for simultaneous translation. Its
$\xi\in\wh G$ Fourier block is $A(\alpha_0^v\xi)$, covered by
the exclusions since $\lambda^v\xi\in\laL$ and $\nu^v$ is an
allowed unit power. Indeed take the sum of the corrected columns in an orbit
with coefficients $\xi(g)^{-1}$. It has the required character,
valuation one at the original lift, and zero selected logarithms.
This is exactly the lift of the corrected column downstairs by
uniqueness, since all these primes split completely. The local
readings agree on restriction at the chosen position.
This calculation is in characteristic zero and permits $p\mid D$.

Write $f_\xi$ for the downstairs determinant at $\alpha_0^v\xi$,
$C_\xi$ for the $i_*$ diagonal cofactor. The upstairs determinant
after $W=1$ is
\[
        \prod_\xi f_\xi+
        \frac{U}{|G|}\sum_\xi C_\xi\prod_{\xi'\ne\xi} f_{\xi'} .
\]
Indeed its varied diagonal entry in the inverse at $U=0$ is the
average of the corresponding entries in the Fourier blocks.
The $f_\xi$ are irreducible and pairwise distinct, since
\eqref{eq:torsionreading} determines the sole torsion root
on each joint generator. Each depends on $T_{i_*}$ whereas
$C_\xi$ omits that row and has constant one. In particular
$f_\xi\nmid C_\xi$. Thus reduction modulo
each $f_\xi$ leaves one nonzero summand in the linear coefficient.
This primitive linear polynomial in $U$ is absolutely irreducible.
Every upstairs analytic factor is nonconstant since it restricts
to $1+U$ at $T=0$. Count factors as before. The one for
$\widetilde\alpha$ matches one such determinant.

Set $U=0$. The new supporting prime leaves a nonzero Euler
constant $1-\nu(\gamma)$. On the remaining pulled-back omissions
apply \eqref{eq:prodmeasure} before taking leading forms of degree
$j|G|$ for $j$ downstairs primes. Normalizing by the pure $W$
coefficient cancels the constants. Thus
\begin{equation}\label{eq:label-coset}
       \prod_{\xi\in\wh G}F_{\alpha_0\xi}
                       =\prod_{\xi\in\wh G}f_\xi .
\end{equation}
Both $F_{\lambda\nu}$ and $F_{\delta\nu}$ occur on the left.
Their matched characters must restrict to the same character on
$G_K$. Indeed all right factors are irreducible, and
\eqref{eq:torsionreading} recovers a character on the joint
generators from its factor. Let $u_\lambda,u_\delta$ denote the
downstairs exponents for their prime-to-$p$ parts. Since the
$p$-parts were fixed and $\lambda|_{G_K}=\delta|_{G_K}$, we get
$\rho^{u_\lambda-u_\delta}|_{G_K}=1$.
Total ramification at $s$ gives $\operatorname{ord}(\rho|_{G_K})
=\operatorname{ord}\rho$. Hence $u_\lambda\equiv u_\delta$
modulo this order. The prime-to-$p$ part of $\delta$ has order
divisible by all these orders. Taking $u=u_\delta$ proves
\eqref{eq:labelled}.
\end{proof}
\endgroup

\section{Reconstruction up to one power}\label{sec:reconstruction}

\begin{theorem}\label{th:reconstruction}
For both types take integral measures over all finite abelian
extensions of $M$ with the induced types. For each field fix one coefficient
DVR as in Section~\ref{sec:rigidity} for all omissions. Assume the Euler rule,
nonvanishing as a series on every finite branch of the free tower
on $M$, the uniform leading formula \eqref{eq:pole-lead}, induction
\eqref{eq:prodmeasure} with a group ring unit for common omissions, and reflection
\eqref{eq:reflect} on nontrivial new characters at places split
on the old prime-to-$p$ labels and $\omega$. Then there is
a unique $u\in\prod_{\ell\ne p}\Z_\ell^\times$ fixing $\omega$ such
that for the selected type, simultaneously for all finite data of
Section~\ref{sec:rigidity},
\[
             (P^S_{\rho})=(D^S_{\rho^u})\quad
                   \text{in }O[[\G]][\Delta].
\]
Only the displayed prime-to-$p$ character changes. In particular
the equality without relabelling holds whenever its order divides
$\operatorname{lcm}(2,\operatorname{ord}\omega)$.
\end{theorem}
\begin{proof}
The preceding comparison uses only these properties. All main and
companion primes eventually split on the old labels.
For a given old datum and a prescribed test impose on $u$ the
condition of Proposition~\ref{prop:cross} comparing
$D_{\rho^u}$ to $P_\rho$. This is a closed condition on the
compact group of powers, depending only on $u\bmod\operatorname{ord}\rho$.
We show that any finite list of these conditions is attainable.

Pass to subsequences so the test tuples together form disjoint
centers with mutually trivial rays. Indeed, within each batch
choose the tuples successively, requiring later Frobenii trivial
on earlier rays and later rays trivial at earlier primes. These
hold eventually for each fixed choice by admissibility. In batch
$k$ take each original index $n_s(k)\ge k$ and retain its full
order. Use the common inertia normalization until both limits
below have been taken.
Use common old omissions. Apply Proposition~\ref{prop:labels}
to the union of the finite characters $\rho\beta$, $\beta\in\wh\Delta$
read via the label map, including also $1,\omega$. The power
fixes $\omega$. Indeed reflect the finite label $\omega$ into
the trivial tame label in \eqref{eq:power-law}. The two matched
tame labels multiply to $\omega$ on the joint generators.
A unit modulo the finite orders lifts to the compact group.

Take a test tuple $J$ of size $r$. For a retained $\chi=\rho\beta\nu$
put $\chi'=\rho^u\beta\nu$. Then
\[
 (-1)^r\lim_n p_n(\chi)/P(\chi)
       =[\prod_{i\in J}T_i]F_\chi
       =\det A(\chi')_{J,J}.
\]
Indeed before putting $W=1$ set the other main variables to zero
and extract $(-W)^{j-r}$ by Euler deletion. In the mixed coefficient
on $J$ set $W=0$. The companion leaves only its Euler constant
because terms missing any variable tend to zero. This constant
cancels with the same factor in the pure $W^j$ coefficient.
For extra old omissions the new rays are locally trivial.
Old values and mixed terms acquire the same Euler product on
each side, separately nonzero at these angles. These two products
need not agree. Equivalently an old unramified cocycle gains
the primitive $z(\Fr_l)/(\chi'(\Fr_l)-1)$ with fixed denominator.

By \eqref{eq:response} and \eqref{eq:readA} for $\chi'$ the
analogous limit of $d_n$ is $D(\chi')(-1)^r\det A(\chi')_{J,J}$.
Hence $\lim_n(d_nP-p_nD)=0$ at all detecting angles.
Rescaling rays multiplies both mixed coefficients
by the same unit, since modulo $J_n$ a monomial missing a variable
vanishes by the Euler rule. On returning to the original generators retain only convergence
of the cross difference, unaffected by these varying units.
The lifts modulo $J_n$ are harmless there. For each character of
$\Delta$ multiply by $H_0$ and invert on each fixed finite quotient
of $\G$. This gives convergence to zero in the maximal ideal
topology. Cancel $H_0$ by additivity of the maximal ideal order,
then invert on the fixed $\Delta$. These inversions cost only fixed
precision for each quotient. Thus the required subsequence works.
Compactness in the subgroup fixing $\omega$ gives one $u$ for all data. Apply
Proposition~\ref{prop:cross} with $v=u^{-1}$ and
Corollary~\ref{cor:units}.

For uniqueness take a ray $\rho$ of arbitrary prime-to-$p$ order
and a retained $\chi=\rho\nu$. Any power giving the ideal equalities
gives the same displayed face formula for every subset $J$ of
the batch. Indeed if the multipliers are $U_J$, before specializing
in the free tower the common Euler product $E_J$ gives
$D_\emptyset E_J\operatorname{aug}U_J=D_\emptyset E_J U_\emptyset$.
Both factors are regular, so the units agree upon augmentation.
Lower terms vanish in the limit. The one- and two-variable coefficients
now recover the character by \eqref{eq:torsionreading}, proving uniqueness.
\end{proof}

\section{A finite orbit and two split places}\label{sec:def-prep}

Suppose $u\not\equiv1\bmod m$ for some $m>1$ prime to $p$. Put $m_*=2m$ for odd $p$, $m_*=m$ at two.
Write $\tau=\tau_{M/F}$. Take a unitary character $\mu$ of $M$
with infinite part $\prod_{\sigma\in\Sigma} z_\sigma/|z_\sigma|$,
restricting to $\tau$ on base ideles and unramified above $p$.
At a fresh split place $s$ of norm $1\bmod m_*l$ for an odd
prime $l\nmid pm_*$ prescribe opposite unit characters of order $m_*$.
Take $s$ so a single-place ray of order $l$ exists on the chosen
side by Section~\ref{sec:rigidity}, imposing also the roots of unity.

For existence extend the remaining base unit characters, trivially
almost everywhere. The principal elements in the specified group
modulo $F^\times$ embed via $x/x^c$ into $\mu(M)$ by the unit theorem.
At one more split pair away from the order of this finite group,
reduction of the ratio is injective. Extend the inverse discrepancy
on that subgroup to the residue group and use opposite unit characters.
The prescription now kills principal elements and extends over the
finite class quotient. Put $\lambda=\mu|\cdot|_M^{1/2}$,
$\theta=\wh\lambda=\rho\gamma$ with $\rho$ of order prime to $p$,
$\gamma$ pro-$p$. The principal relation gives algebraicity and
$\theta\theta^c=\eps$.

Take the finite orbit $v=1,u,u^2,\ldots\bmod\operatorname{ord}\rho$.
Put $\theta_v=\rho^v\gamma$, $\Xi_v=\theta_v^2$,
$\mu_v=\rho^{v-1}\mu$. These twists preserve the base restriction
and are still unramified over $p$. Indeed $u$ fixes $\omega$ and
also the prime-to-$p$ part of the base cyclotomic character, since
complex conjugation adds at most a sign. At selected inertia
$\rho=\omega$ and at opposite inertia it is trivial.
Write $\gamma=\delta_p(\kappa\circ a)$ using the weight-one
avatar $\kappa\circ a$ of Section~\ref{sec:labels}. The quotient
$\delta_p$ has finite $p$-power order by the common type and
class group finiteness.
For common omissions $S$ the values $P^S(\Xi_v)$ are nonzero by
the zero-free line for $\mu_v^2$ and \eqref{eq:katz-moment}.
The selected uniformizer value on the Hecke side has valuation
$-2f_w$, hence differs from $q_w^{-1}$. Thus $D^S(\Xi_v)\ne0$ by
reconstruction at the preceding member.

Fix a conjugation-stable $S$ including the bad places and absolute
differents away from $p$. Divide the order-$l$ ray by its conjugate
to obtain $\psi_0$. For some finite $\nu$ of $\G$, putting
$\psi=\psi_0\nu$, we have
\[
             P^S(\theta_v\psi) P^S(\theta_v\psi^c)\ne0\qquad\text{for all }v .
\]
Indeed as functions of $\nu$ these are nonzero series over
$\G$, by high weight nonvanishing, translation and conjugation.
Use finite Fourier inversion on the finite product. Allow ramification
of $\psi$ at $p$.

Use $\pi_{v,\eta}=\mathrm{AI}_M^F(\mu_v\eta)$ for the
anticyclotomic twists below and $\sigma=\mathrm{AI}_M^F\psi$.
They are cuspidal of weights two and one with central characters
$1$ and $\Omega=\tau\psi|_{\A_F^\times}$ by
\href{https://publications.ias.edu/sites/default/files/automorphic-forms-on-gl2_rpl_9.pdf\#page=213}{Jacquet--Langlands, Proposition 12.1}~\cite{JL}.
Indeed the inducing characters differ from their conjugates at
infinity or at $s$. At every finite place $\sigma$ is a principal
series of finite order characters, since at nonsplit places
$\psi$ is unramified and thus locally a norm pullback.
Fix a product level $U=\prod_x U_x$ for all $\pi_{v,1}$, maximal outside $S$, including
at $p$. Choose a good adjacency operator distinguishing each
different $M$-induced system at this level from each $\pi_{v,1}$ by strong
multiplicity one. This gives a finite list.

\step{Moving the Frobenii.}
On the chosen side of $s$ take prime-to-$p$ inertia lifts
$b_s,y$ with $\theta(b_s)=\zeta$ primitive of order $m_*$,
$\theta(y)=1$, $\psi(y)=z\ne1$ of order $l$. This uses coprimality and ensures
they fix all $p$-power radicals of elements of $M^\times$.
Let $g_0$ be a lift of a sufficiently deep selected $p$-unit times
the inverse conjugate lift, so $\eps(g_0)=1$ and $\theta(g_0)$
is a nontorsion principal unit by openness of the norm.
Take $g_0$ in both kernels of $\psi,\psi^c$. For
$b\in G_M$ with $a=\eps(b)$ an integer $>1$ put
\[
       g=g_0^a b g_0^{-1} b^{-1},\qquad
       t=\Xi_1(g)^{p^k}-1,\quad n=10k,\quad d=p^n .
\]
Use for $b$ an arithmetic Frobenius away from $p$. Cyclotomic
conjugation shows that $g$ fixes the same radicals. Yet
$\Xi_v(g)=\Xi_1(g_0)^{a-1}$, so $v_p(t)=k+O(1)$.

Take two varying split places $q_0,q_1$ of $F$, absolute degree
one with distinct residue characteristics. Choose geometric
Frobenii $F_i$ on specified sides by Chebotarev with targets
\begin{equation}\label{eq:def-targets}
               y g^{p^k},\qquad y g^{p^k} [h,\tau_{0,+}],\qquad h=b_s g_0 .
\end{equation}
Use tame generators
$\tau_{i,+}$ as in Section~\ref{sec:response} and
$\tau_{i,-}=c\tau_{i,+}c^{-1}$. Impose the old characters to
precision $p^n$, including $\mu_d$, and record at the second step
the first-prime cocycles below for every $v$ and their conjugates
in a common finite normal quotient.

Put $Q_i=N_F q_i\equiv1\bmod d$. Take an order-$d$ ray on the
chosen side $w_i$ of each $q_i$, locally trivial at $pS$, the
distinguishing list and both positions of the other prime.
The targets fix the required radicals since $h,\tau_{0,+}$
lie in $\ker\eps$ and act on them by commuting translations.
The first ray vanishes on the second target on both sides.
Write $R=O_0[\Delta]$, $\Delta=(\Z/d)^2$, over a fixed finite
coefficient DVR containing the old data. Write $\ell_i$ for
the rays with values in the group basis, normalized at
$\tau_{i,+}$ to the respective generator $Y_i=1+T_i$. Put
\[
 \eta_i=\ell_i/\ell_i^c,\quad \eta=\eta_0\eta_1,\qquad
 \chi=(\ell_0/\ell_1)|_{\A_F^\times},\quad
 \vartheta=\eta(\chi\circ\Nm_{M/F})=(\ell_0/\ell_1^c)^2 .
\]
By full inertia choose uniformizers $\varpi_i$ so
$\ell_i(F_i)=\ell_i^c(F_i)=L_i$. Thus $\eta_j(F_{i,\pm})=1$
for all $i,j$, using conjugate lifts. Keep
$\chi(\varpi_i)=L_i^{2(-1)^i}$. Write $S^+$ for $S$
with all four positions added, $S^\sharp=S\cup\{w_0,\bar w_1\}$.
An angle of $\Delta$ is regular when both unit characters
have nontrivial square.

\section{A Hecke polynomial from the strict module}\label{sec:def-operator}
Use the parallel weight-two Hilbert cusp forms of trivial centre
and level $U$, replacing the level at $x=q_i$ by the kernel
$I_{x,d}$ of $\eta_i$ on the diagonal residue ratio in the upper
Iwahori $I_x$. Take right translations. Use diamonds for these
quotients and spherical adjacency operators at good places,
including all places over $p$. Put $D_v=D^{S^+}(\Xi_v\eta^2)$
in $R$. In this and the next section fix $v$ and suppress it
on $\theta_v,\mu_v,\Xi_v,\pi_{v,\eta}$ and the operators.

\begin{proposition}\label{prop:def-operator}
A polynomial $H$ in the indicated Hecke operators and $U_{q_i}$
below, with integral coefficients, acts on each regular diamond
eigenspace as the orthogonal projection onto the entire $\pi_\eta$
space times
\[
   c_* D_v\prod_{i=0}^1(A_i-B_i),\qquad
       (A_i,B_i)=Q_i(\theta(F_i),\theta^c(F_i)),
\]
where $0\ne c_*\in O_0$ is fixed and $(A_i-B_i)/t\to1$.
\end{proposition}
\begin{proof}
\step{The small algebra.}
Diamonds are unitary and adjacency self-adjoint by triviality of
the centre. They commute. Each joint system has a representation
$r_j$ on a stable lattice with determinant $\eps$ and arithmetic
Frobenius traces given by adjacency away from the level and $p$.
Use the dual of the representation of
\href{https://annals.math.princeton.edu/wp-content/uploads/annals-v179-n2-p03-p.pdf\#page=38}{Barnet-Lamb--Gee--Geraghty--Taylor, Theorem 2.1.1(2)--(4)}~\cite{BLGGT}
with weight $(0,0)$ and trivial polarization character.
Before dualizing it is crystalline above $p$ with filtration
degrees $0,1$. Its $\varphi^{f_w}$ has trace the spherical value,
integral since negative slopes contradict weak admissibility on
the minimal slope subobject. Thus all eigenvalues are integral.
Work in one finite coefficient extension per level. The integral
algebra they generate as joint tuples is finite and compact.
The target evaluations give a surjection to $R$. Indeed at every
angle the new Iwahori types occur by the principal series model
below. Away from $p$ and the level use the traces of
$\operatorname{Ind}_{G_M}^{G_F}(\theta\eta)$ over $R$.
At $w\mid p$ use the fixed spherical value $b+Nw/b$, where $b$
is the arithmetic Frobenius value of the unramified opposite
character. Indeed $\eta$ is locally trivial there.
Diamonds map onto the group basis. Check the relations by
finite Fourier inversion in characteristic zero. Take the integral
local factor $T$ over the maximal ideal of $R$ and write
$\lambda_*:T\twoheadrightarrow R$, $I=\ker\lambda_*$.
Extend operators by zero on the other factors.

The target is ordinary at every $w\mid p$ by
the type of $\theta$. Hence $T_w$ is a unit on this local factor
and the unit root of $X^2-T_wX+Nw$ belongs to $T$ by Hensel,
writing $w$ also for the prime below it. The dualized representations
$r_j$ have unramified quotient $\beta_w$ taking this root on
arithmetic Frobenius and subline of character $\gamma_w=\eps/\beta_w$.
In the original crystalline module take the unit-root lines of
$\varphi^{f_w}$ in all components. Their sum is $\varphi$-stable.
It has $t_N=0$, hence $t_H=0$ by weak admissibility and
$\Fil^0=D_{\rm cris}$. This filtered module is that of the unramified
unit-root character. Full faithfulness gives the subrepresentation
before dualizing
(\href{https://webusers.imj-prg.fr/~pierre.colmez/CF.pdf\#page=23}{Colmez--Fontaine, Proposition 4.2}~\cite{CF}).
At selected $w$ the line character specializes under $\lambda_*$
to $\alpha_1=\theta\eta$. Write $\alpha_2=\theta^c\eta^{-1}$.

Write $r=(r_j)_j$. By Chebotarev all $\tr r(g)$ lie in the compact
ring $T$, with the specified target. Split $r(b_s)$ by its two roots
in $T$, distinct modulo the maximal ideal, with projectors
$e_1,e_2$ ordered by $\alpha_1,\alpha_2$. All $r_j$ in this factor
are absolutely irreducible over $G_F$. A stable line would triangularize
the matrices in this basis. For $g\notin G_M$ both traces at
$g,b_sg$ are zero residually, forcing both diagonal entries of
$r_j(g)$ to vanish residually, impossible. If $r_j|_{G_M}$ is reducible, a stable
line and its distinct conjugate give induction from a character
$\delta$. At each pair above $p$ one restriction of $\delta$ on
units is the norm and the other trivial by the ordinary quotient.
Dividing its idele character by these norms gives the finite
part of a weight-one Hecke character of the resulting type, by
the principal relation. Unitarize by $|\cdot|_M^{-1/2}$.
Its quadratic induction has the same good traces and central
character by the determinant, hence is the given system by
strong multiplicity one.

\step{Keep the local primitives.}
Let $\mathcal A$ be the $T$-span of $r(G_M)$. The two functions
$\tr(e_i\,\cdot)$ on it have values in $T$ and specialize to
$\alpha_i$ on group elements, by the trace identities at $g,b_sg$.
After specialization each function is multiplicative by bilinearity.
Take $X\in e_1\mathcal A e_2$ and replace the projectors by
$E_1=e_1-X$, $E_2=e_2+X$. The functions
$a_i(g)=\tr(E_i r(g))$ have the same specializations since
$\lambda_*\tr(Xr(g))=0$ by multiplicativity.
The first line is unchanged. In every non-$M$-induced coordinate
the second line can be moved, by irreducibility on $G_M$.
Avoid finitely many proper affine subspaces over the infinite
coefficient field to choose integral $X$ making all the selected
ordinary lines graphs over the first line in these coordinates.

In the product of the lower-left Hom spaces on just these
coordinates, form the $T$-module $\mathcal M$ generated by
$B(g)=E_2r(g)E_1$ for $g\in G_M$ and by the graph slopes $m_w$.
It is finite since the first set spans an image of $\mathcal A$
and there are finitely many extra vectors. No denominator for
the slopes need be cleared. We have
\[
 \begin{aligned}
 B(gh)&=B(g)a_1(h)+a_2(g)B(h),\\
 B(g)&=(\gamma_w(g)-a_2(g))m_w\qquad(g\in G_{M_w}).
 \end{aligned}
\]
Thus in $\mathcal M/I\mathcal M$ the values $B(g)/\alpha_1(g)$
give a continuous cocycle of character
$\alpha_2/\alpha_1=\eps/(\Xi\eta^2)$, unramified off $pS^+$,
with primitives $-m_w$ at $\Sigma$. Normalize a primitive $t_0$ to zero. The normalized cocycle still
recovers $t_0$ at $b_s$, since $B(b_s)=0$ and
$(\alpha_2/\alpha_1)(b_s)-1$ is a unit. Thus the complementary
strict module surjects onto this quotient, first modulo each
fixed power of the uniformizer and then by completeness. By transposition
and base change,
\[
        D_v\in\operatorname{Fitt}_{0,R}(\mathcal M/I\mathcal M)
             =\lambda_*(\operatorname{Fitt}_{0,T}\mathcal M).
\]
A preimage in the latter Fitting ideal kills every non-$M$-induced
coordinate since some $B(g)$ there is nonzero.

\step{Separate the inductions.}
In the normalized principal series $(\alpha,\alpha^{-1})$ at
a new split place, the two possible restrictions to the diagonal
units for an upper Iwahori type are the inducing characters in
either order. This follows from the two Bruhat cells. For a
regular angle only one cell contributes. Order the characters
with $\alpha$ giving the specified unit character on the chosen
side. The vector supported on the upper Borel times $I_x$,
of value one at one, spans the line. Even when the type is singular
this vector still exists. On the regular line
\[
 U_x=\sum_{b\bmod\varpi_x}\act\begin{pmatrix}\varpi_x&b\\0&1\end{pmatrix}
          \quad\text{has value } Q_x^{1/2}\alpha(\varpi_x)
\]
by evaluation at one, for the chosen uniformizer $\varpi_x$.
The representatives follow by Iwahori elimination, also for $I_{x,d}$
since the diagonal quotient is unchanged. Diagonal units
permute the representatives under conjugation.

At any regular angle the inducing character must therefore be
$\mu'\prod_i\eta_i^{s_i}$, $s_i=\pm1$, where here each $\eta_i$
denotes the corresponding multiplicative specialization. Removing
the twists restores spherical level at both places and leaves
the old bad places and infinity unchanged. Thus $\mathrm{AI}\,\mu'$
occurs at the fixed old level. Use the old distinguishing
operators minus the unwanted old eigenvalues. They kill all systems
except twists of the fixed old target, multiplying the target by
a fixed nonzero $c_*$, since the rays are trivial on this list.
The inducing character of the old target is unique up to conjugation,
which reverses all signs. Use $\mu'=\mu$.

At $q_i$ the chosen uniformizer and mutual triviality give
$U_{q_i}$ values $A_i$ for the correct sign and $B_i$ for the
other one. Multiply by both $U_{q_i}-B_i$, preserving the full
old multiplicity. Finally $A_i-B_i=(Q_i\Xi(F_i)-1)/\theta(F_i)$,
and $\Xi(F_i)\equiv1+t\bmod p^n$ by \eqref{eq:def-targets}.
\end{proof}

\section{A bounded coefficient of a product}\label{sec:def-period}
Let $b_H$ denote the scalar in Proposition~\ref{prop:def-operator}.
We need just one coefficient, after applying $H$.
We prove that there exist $J,V_*\in\C_p[\Delta]$ with uniformly
bounded group coefficients and $V_*(0)$ tending to a nonzero limit
at augmentation, such that on regular angles
\begin{equation}\label{eq:def-period}
                    J\,P^{S^+}(\Xi\eta^2)=b_H V_* .
\end{equation}

\begin{proof}
We use the normalizations of
\href{https://arxiv.org/pdf/0903.3591\#page=68}{Michel--Venkatesh, \S4.1}~\cite{MV}
and a global additive character $\mathbf e$ with real components
$e^{2\pi i x}$, taking Whittaker coefficients with the minus sign.
Write $a(y)=\diag(y,1)$, $n(x)$ upper unipotent,
$w=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$,
$B$ for the upper Borel and $K_v$ for the standard maximal compact.
Use normalized induction $I(a_0,b_0)$ with left diagonal factor
$|a/d|^{1/2}a_0(a)b_0(d)$.
Write $\mathcal B$ for $pS$ on $F$, $\mathcal B^+$ for its union
with $q_0,q_1$. Use a cusp vector $G\in\sigma$ and
\[
 E=L_{\rm fin}^{\mathcal B^+}(1,\Omega\chi^2)\operatorname{Eis}(f),
       \qquad f\in I(\chi,\Omega^{-1}\chi^{-1}).
\]
At infinity take holomorphic weight one in both. Indeed there
$f(g)=|\det g|^{1/2}/(-2\pi i(ci+d))$ for bottom row $(c,d)$,
with $i=\sqrt{-1}$. Its transform at $a(y)$ is
$\one_{y>0}y^{1/2}e^{-2\pi y}$ as for $G$.
The inducing characters differ at infinity, so Eisenstein
continuation is regular here. Outside $\mathcal B^+$ take
spherical vectors $W_G(1)=f(1)=1$ locally. At $\mathcal B$ use
fixed tensors specified below. At both new places $G$ is spherical.
Take $f$ supported on $BI$ at $q_0$, $BwI$ at $q_1$, of value
one at $1,w$ respectively. Since $\chi$ has opposite exponents
there, both give the desired right diamond type. The product
$GE$ is cuspidal of weight two and trivial centre. Average the
product by simultaneous right translations at $\mathcal B$ to
the old level, obtaining $A$. This costs a fixed denominator.

\step{Uniform lifting.}
For a holomorphic vector $L$ of weight $j$ and a finite idele $y$
put $a_L(y)=|y|_f^{-j/2}W_{L,f}(a(y))$, removing the real factors
$\one_{s>0}s^{j/2}e^{-2\pi s}$. For every regular angle and each
fixed old translate, suppressing translation signs,
\[
         a_{GE}(y)=\sum_{0\ll b\ll1,\ b\in F}
                         a_G(by)\,a_E((1-b)y).
\]
Indeed at upper triangular new arguments both constant terms of
$E$ vanish. The first vanishes by the support at $q_1$, the
intertwining term by unit averaging on each shell at $q_0$ since
$\chi^2$ is ramified. The product formula cancels the real powers
of $b(1-b)$ against the finite normalizations. The sum is finite
by the real box and the fractional ideal support at finite places.

We check that each summand has a bounded group ring lift uniformly
in $y,b$. In the Eisenstein Fourier integral unfold the big cell
to the full additive adeles first in the convergence domain,
with inducing twists $|\cdot|^{s},|\cdot|^{-s}$ and normalizing
argument $1+2s$, then continue to zero. Outside $\mathcal B^+$
the spherical initial factors
$1-(\Omega\chi^2)(\varpi_v)/Q_v$ cancel with the normalization.
Both weight-one coefficients there are complete homogeneous sums
of the two inducing values for nonnegative valuation, zero otherwise.
These lift integrally by group monomials.
At the fixed places all inducing characters have finite order.
For a fixed local section $f'\in I(a_0,b_0)$ the normalized
coefficient is up to fixed scalar
\[
           b_0(y)\int f'(wn(x))\mathbf e_v(-xy)\,dx .
\]
For $|x|$ large the section equals
$|x|^{-1}(b_0/a_0)(x)f'(1)$, cancelling the shell volume.
Each unit integral and the remaining compact part use fixed
partitions into balls. On each ball the additive integral is
zero or its volume times a root of unity. For fixed $y$ the tail
vanishes by orthogonality. Thus even above $p$ denominators are
uniformly bounded. Right unipotent invariance under an open
subgroup bounds valuations below.

At a new place of norm $q$ put $\kappa=a_0/b_0$, ramified
of exponent one. For the $BI$ section the integrand section
is $|x|^{-1}\kappa^{-1}(x)\one_{|x|>1}$, leaving just
$v(x)=-1-v(y)$. For $BwI$ it is $\one_{\OO_v}(x)$. Thus the
normalized coefficients are respectively
$D(\kappa)a_0(y)$ and $b_0(y)$ on $v(y)\ge0$, zero otherwise, with
\[
 D(\kappa)=q^{-1}\kappa(\varpi)
             \sum_{u\in k_v^\times}\kappa^{-1}(u)
                                      \mathbf e_v(-u/\varpi).
\]
They lift integrally since $p\nmid q$. Thus the summands and
the old average all lift to $p^{-C_0}\OO_{\C_p}[\Delta]$ for
one $C_0$ independent of $k,b,y$, by the ultrametric inequality. For the weight-two coefficients, adjacency acts by
$a(y\varpi_v)+Q_v a(y/\varpi_v)$ and $U_{q_i}$ uses only the
first term, on the support $y_v\in\mathfrak D_v^{-1}$ and zero
outside. Indeed summing over the upper translations gives $Q_v$,
cancelled by $|\varpi_v|$. Diamonds act by monomials. Thus for any
fixed $y_*$ the coefficients
$\jmath(a_{H A}(y_*))$ have a bounded lift $J$. Use $\jmath^{-1}$
only on the finite Hecke data. The lift is constructed before
splitting the angles and uses no division by the group order.

\step{A nonzero old functional.}
By \href{https://arxiv.org/pdf/0903.3591\#page=24}{ibid., (2.2)--(2.5), Lemma 2.2.3}
the squared norm of a target tensor is a fixed constant times
$\Lambda(1,\pi_\eta,\mathrm{Ad})\prod_v N_v(W)$, where
\[
 N_v(W)=\frac{\int|W(a(y))|^2\,d^\times y}
                 {\zeta_v(1)L_v(1,\pi_\eta,\mathrm{Ad})/\zeta_v(2)} .
\]
The inner product with $GE$, conjugating the target, unfolds by
\href{https://arxiv.org/pdf/0903.3591\#page=83}{ibid., (4.26)--(4.27)}
and \href{https://arxiv.org/pdf/0903.3591\#page=55}{(3.28)--(3.29)}.
Apart from the normalizing $L$-value of $E$ its local integrals are
\[
 Z_v(W)=\int_{K_v}\int_{F_v^\times}
      \overline{W(a(y)k)}W_G(a(y)k) f(a(y)k)
                                  |y|^{-1}\,d^\times y\,dk
\]
with compact mass one. At good spherical places with $W(1)=1$,
$N_v=1$ and $Z_v=L_v(1/2,\widetilde\pi_\eta\times\sigma\otimes\chi)/
L_v(1,\Omega\chi^2)$.

At each $v\in\mathcal B$ choose $y_{*,v}$ so evaluation at
$a(y_{*,v})$ on the target old invariant space is nonzero, by
the Kirillov model. Elsewhere put $y_{*,v}=1$. Expand the
orthogonal projection in pure tensors, using orthonormal old
bases for $N_v$. The old average drops out in pairing. Explicitly for this pure
tensor basis $\mathscr E$ of the target diamond space,
\[
 a_{HA}(y_*)=b_H\sum_{e\in\mathscr E}
      \frac{\langle GE,e\rangle}{\langle e,e\rangle}a_e(y_*)
\]
on regular angles, with the finite Hecke scalars read via
$\jmath^{-1}$. Evaluation
of the projection replaces the conjugated old vector in $Z_v$
by $\sum_j W_j(a(y_{*,v}))\overline{W_j}$, nonzero there.
Select $W_G(a(y))$ nonzero there by translation, then cut it to a
small ball of constancy by character averaging unipotent translates. Take $f$ supported on $BV$, equal to one on a sufficiently
small common stabilizer $V\subset K_v$ trivial on both inducing characters. The inner integral is
nonzero at one, constant on $(B\cap K_v)V$ by change of unit,
central and additive character cancellation, and zero outside.
At infinity weights cancel and the radial integral is proportional
to $\int_0^\infty y e^{-4\pi y}\,d^\times y$, with equal contribution
from both components. These factors are fixed and nonzero.

\step{Two local ratios.}
Write $\alpha$ for $\mu\eta$ on $w_i$. Divide the target $BI$
Whittaker function by $D=D(\alpha^2)$ to normalize it at one.
The preceding integral and the identity
$wn(x)w=-\left(\begin{smallmatrix}1&0\\-x&1\end{smallmatrix}\right)$
give
\[
 |y|^{-1/2}(W(a(y)),W(a(y)w))=
 \big(\alpha(y)\one_{v(y)\ge0},\
           q^{-1}D^{-1}\alpha^{-1}(y)\one_{v(y)\ge-1}\big).
\]
Indeed the second section in the integral is $\one_{\varpi\OO_v}$.
Here $|D|^2=q^{-1}$ by finite orthogonality. The adjoint factor is
$\zeta_v(1)$, so $N_v=q/(q+1)$. Let $\beta,\beta'$ be the
spherical parameters of $G$, and put
\[
 E_i^{\rm loc}=\prod_{b\in\{\beta,\beta'\}}
     (1-Q_i^{-1/2}b\alpha(\varpi_i)^{s_i}\chi(\varpi_i))^{-1},
 \qquad(s_0,s_1)=(-1,1).
\]
At $q_0$ only $I$ contributes. At $q_1$ the $q$ cells $n(b)wI$
give equal contributions by cancellation of phases. The spherical
vector cuts both sums to $v(y)\ge0$, giving $E_i^{\rm loc}$ by
summing its homogeneous polynomials. The cell masses $1/(q+1)$
and $q/(q+1)$ thus give $Z_v/N_v$ respectively
$Q_0^{-1}E_0^{\rm loc}$ and $D E_1^{\rm loc}$, since
$\overline{q^{-1}D^{-1}}=D$.

The good denominators cancel. As $\pi_\eta$ is self-dual, induction
splits the numerator into the two Hecke values at $1/2$ for
$\mu\phi\vartheta$, $\phi=\psi,\psi^c$. The two $E_i^{\rm loc}$
restore exactly the unramified factors at $\bar w_0,w_1$. Keep
the full $L_F(1,\tau)$ in the adjoint value. Its remaining factor
is $L_M(1,\mu^2\eta^2)$, ramified at all four positions.
The old and infinite factors are fixed, including the selected
Gauss factors. The periods cancel in weights $1,1,2$. Thus
\eqref{eq:katz-moment} gives \eqref{eq:def-period} with
\[
 V_*=C\,Q_0^{-1}\jmath(D_{q_1})
                  \prod_{\phi=\psi,\psi^c}P^{S^\sharp}(\theta\phi\vartheta)
\]
for a fixed $C\ne0$, using the displayed group polynomial for
$D_{q_1}$. Its augmentation after comparison is $-\theta(F_1)^2$
by summing the nontrivial phase over nonzero residues. Thus
$V_*(0)\to-C(1-z)^2(1-z^{-1})^2P^S(\theta\psi)P^S(\theta\psi^c)
\ne0$. No projection formula at a singular angle was used.
\end{proof}

The difference in \eqref{eq:def-period} with the labels retained
has every fixed-degree coefficient $o(1)$.
Indeed writing $N_i$ for the norm of $2(\Z/d)$ in slot $i$,
for some fixed $C_1$ we have
\[
 p^{C_1}\big(J P^{S^+}(\Xi\eta^2)-b_H V_*\big)
              \in (N_0,N_1)\OO_{\C_p}[\Delta].
\]
The quotient
is free by grouping into cosets of these subgroups, and regular
angles detect it after inverting $p$. For $e=(2,d)$ the norm is
$\sum_{j=0}^{d/e-1}\binom{d/e}{j+1}((1+T)^e-1)^j$.
It and its coset translates have valuation at least
$v_p(d/e)-\lfloor\log_p(L+1)\rfloor$ through degree $L$.

\section{Two scaled variables and the actual module}\label{sec:last}

\step{The arithmetic limit.}
At every $v$ take the single-position cocycles of
Lemma~\ref{lem:response} for $\xi=\Xi_v$ and its dual, before
subtracting conjugate rays. The actions at all four positions
are trivial modulo $p^k$. Use the indicated generators
$\tau_{i,\pm}$, conjugate Frobenius lifts, and write $A_{ij,v}$
for the two-by-two matrix of readings at $q_i$ of the cocycles
for $q_j$. Take a common convergent subsequence for all entries. They are
bounded in fixed finite coefficient fields. Denote the limits
by the same letters.

Use bounded lifts in $T_i$, normalized at augmentation over the
free tower as in Section~\ref{sec:response}. Set $T_i=t X_i/2$.
Through degree six we have
\begin{equation}\label{eq:def-polynomial}
 \frac{D_v(tX/2)}{t^4}\longrightarrow D^S(\xi)\,\mathcal D_v,\qquad
 \mathcal D_v=
 \det\begin{pmatrix}
 I-A_{00,v}X_0 &-A_{01,v}X_1\\
 -A_{10,v}X_0 &I-A_{11,v}X_1
 \end{pmatrix}.
\end{equation}
Indeed eliminate the old block, invertible at augmentation with
determinant $D^S(\xi)\ne0$. Through each fixed degree its inverse
costs only fixed denominators. The remaining block has constant
diagonal $1-\xi(F_{i,\pm})=\mp t+o(t)$ and no other constant
entries by \eqref{eq:def-targets}. Here $o(t)/t\to0$.
For its linear part work first modulo $p^k$. As in the column
calculation of Lemma~\ref{lem:response} set one new primitive
$(j,\pm)$ to one, the others to zero, solve the old rows and
multiply through by the old determinant. The old coordinates
have zero constant term. The last relations pair to zero at
augmentation, so every cocycle and inertia equation holds to first
order. The only new inertia before clearing denominators is
$\pm2T_j$ there. No Frobenius row has a linear correction from its
primitive since $\eta^2$ is trivial on those lifts. Thus by
uniqueness the linear column is the corresponding cocycle column
times $\pm2T_j$ up to $o(1)$ in its coefficients. After scaling,
divide each column by $\mp t$. Higher terms disappear and the four
signs multiply to one. Products of lifts cost $O(p^{n-O(1)})$ in
fixed degrees by the relations $(1+T_i)^d-1$. This is negligible
even after dividing by $t^6$, also for $p=2$.

\step{The off-diagonal trace.}
Put $x_v=\Xi_v(h)=\zeta^{2v}\Xi_1(g_0)$.
By \eqref{eq:def-targets} the limits are
\[
   A_{10,v}=\diag(x_v-1,x_v^{-1}-1),\qquad
   A_{01,v}=\diag(x_v^{-1}-1,x_v-1).
\]
Indeed $y$ contributes zero by trivial action and prime-to-$p$
inertia, and $g^{p^k}$ contributes $o(1)$ by the geometric sum.
The commutator contributes $\xi(h)-1$ only on its own inertia
column. Use conjugation for the second row. For the reverse entries
apply reciprocity to the dual cocycles, on which $h$ acts by the
inverse character. With $C=\diag(1,-1)$ this gives
$A_{01,v}=C(A_{10,v}^\dagger)^t C$ by the inverse Kummer convention
on the negative side. Both signs cancel on each matching pair. Thus
\begin{equation}\label{eq:def-trace}
 [X_0X_1]\log\mathcal D_v=-\tr(A_{01,v}A_{10,v})
                          =-2(2-x_v-x_v^{-1}).
\end{equation}

\step{A cycle.}
Apply reconstruction to $\rho^{2v}$ with finite labels
$\delta_p,\eta_0,\eta_1$. Send the free variable to $\kappa^2$,
the first label to its squared values and each ray generator to
$Y_i^2$. Thus $P^{S^+}(\Xi_v\eta^2)=U_vD_{uv}$ with $U_v$ a unit.
Surjectivity of squaring is immaterial. Scale \eqref{eq:def-period} and divide
by $t^6$ through degree six. The error vanishes in the limit
since $n=10k$. The right side tends to $c_v\mathcal D_v$ with
$c_v\ne0$ by Proposition~\ref{prop:def-operator}. On the left
$D_{uv}/t^4$ has limit with nonzero constant. Thus
$t^{-2}(J U_v)(tX/2)$ converges by division modulo $(X_0,X_1)^7$. Its limit
has degree at most two by boundedness before scaling. Hence
$\mathcal D_{uv}\mid\mathcal D_v$ as polynomials, since the
degrees of the products are at most six. Around the finite orbit
all these polynomials are equal by their constant terms.
By \eqref{eq:def-trace}, $x_u=x_1$ or $x_1^{-1}$. The latter is
impossible since $\Xi_1(g_0)$ is nontorsion. Thus
$\zeta^{2(u-1)}=1$, contradicting the choice of $m$. This proves
the first assertion of the proposed theorem.

\step{The actual module.}
Return to an arbitrary finite $\theta$ and take $S=S_\theta$ at its conductor. Put $L=M_\theta M_\infty$,
$G=G_{pS}$, $H=\Gal(M_{pS}/L)$, $\mathcal G=G/H$ and
$\mathcal R=O_0[[\mathcal G]]$. Let $X(L)$ be the Galois module of the
maximal abelian pro-$p$ extension of $L$ unramified outside $\Sigma$,
with conjugation action and coefficients extended to $O_0$.
At every strict $v$ the tower already contains locally the unramified
$\Z_p$-extension of $M_v$, by cyclotomic Frobenius away from $p$
and a type avoiding $v$ at $p$. Thus unramified pro-$p$ extensions
over $L$ split there. For the tautological character
\begin{equation}\label{eq:actual}
 0\to X(L)\to Y_{\mathcal R}\to
      \bigoplus_{v\in J}O_0[[\mathcal G/\mathcal G_v]]
                       \to O_0\to0 .
\end{equation}
Indeed for the augmentation ideals take $C=(I_G)_H$ with universal
cocycle $z(g)=g-1$. The kernel of $C\to I_{\mathcal G}$ is
$H^{\rm ab,p}\otimes_{\Z_p}O_0$, via $z$. Quotienting by its image
makes $z$ descend, and $g\mapsto g s(\bar g)^{-1}$ modulo commutators,
for a continuous set section $s$ with $s(1)=1$, gives an additive
retraction on the augmentation ideal. Such sections follow by
successive lifts of coset representatives over a countable cofinal
system. All spans here are closed. Kill the local $z(H\cap G_v)$
for $v\in J$ and their translates. This replaces the kernel by
$X(L)$ since inertia outside $pS$ is already killed.
The new local maps $z_v$ on $\mathcal G_v$ extend linearly to maps
from $\ker(\mathcal R\to O_0[[\mathcal G/\mathcal G_v]])$ to the
quotient of $C$, sending $[y]([g]-1)$ to $[y]z_v(g)$.
This is well-defined by choosing coset representatives and using
the cocycle identity. Adjoining the primitives identifies these maps
with the inclusions in the corresponding free summands of
$\mathcal R^J$. The resulting graph meets the old summand trivially.
Split off the normalization summand by adding $C\to I_{\mathcal G}$
and the coordinates of $\mathcal R^J$. This gives \eqref{eq:actual}.

Take the maximal character quotient by $[g]\mapsto\theta(g)[a(g)]$
and localize in height at most one. Every term to the right of
$Y_{\mathcal R}$ and all its higher Tor groups vanish. Indeed a
decomposition difference killing the term becomes a unit, by local rank
at $p$, actual inertia away from $p$ in characteristic zero, and
infinite cyclotomic Frobenius at the vertical prime.
Thus the actual and strict quotients agree in codimension one.
Taking lengths and extending scalars gives the characteristic ideal.

\step{The full ray class tower.}
Let $L=M(\mathfrak C p^\infty)$ for a modulus away from $p$
of support $S$. Split $\Gal(L/M)=D\times W$ with $D$ finite
and $W$ free over $\Z_p$. The map to $\G$ splits on $W$,
say $W=B\times\G$. Fix $O$ containing the measure coefficients
and the values on $D$. On each prime-to-$p$ component of $D$
apply the first assertion with labels $D_p\times(B/p^nB)$.
Any further finite coefficient extension descends by faithful
flatness. By finite presentation and compatibility this gives
equality of the universal strict Fitting ideal and the measure
ideal modulo $([p^n b]-1:b\in B)$ for every $n$. These relations
lie in the $(n+1)$st power of the maximal ideal. Thus the equality
holds by closedness, also over $O[[D\times W]]$ by prime-to-$p$
Fourier inversion.

For $\theta$ on $D$ with conductor away from $p$ equal to
$\mathfrak C$, put $\pi_{\theta,W}([g])=\theta(g_D)[g_W]$ and
$P_{\mathfrak C,\theta,W}=\pi_{\theta,W}P_M^{\co\cup S}$ on
the ray quotient. Its $B$-augmentation is nonzero by high weights.
Apply \eqref{eq:actual} to this $L$ and map. All local arguments
apply since $W$ maps onto $\G$. Thus
\[
 \operatorname{char}_{O[[W]]}X_\Sigma(L)^{(\theta)}
          =(P_{\mathfrak C,\theta,W})
          =\big(p^{-v_p(I_M)}\pi_{\theta,W}\mu_{\rm HT}^{\rm geom}\big).
\]
This is the full tower formulation of
\href{https://link.springer.com/article/10.1007/BF01232236}
{Hida--Tilouine, Main Conjecture 1.3.2} with geometric reciprocity,
action $g x g^{-1}$ and the reduced measure of Section~\ref{sec:poles}.
Changing the Artin convention inverts group elements and changes
the evaluated character to its inverse. The full-index ideal is
strictly smaller if $p\mid I_M$.

\section*{Author contributions and use of AI}
\phantomsection\addcontentsline{toc}{section}{Author contributions and use of AI}
The author set the research direction and guided the AI tools in comparing alternative approaches, simplifying the proof and seeking a conceptual explanation for the character matching. The author reviewed and understood the overall strategy and the main conclusions. The author has not checked the proof step by step.

OpenAI's ChatGPT and Codex were used extensively to develop the mathematical arguments, draft and revise the text, locate references, write and run computational checks, and conduct internal reviews. Most of the text was AI-generated. The computations test local formulas and finite models. They do not verify the global proof.

\smallskip\noindent{\small © 2026 Zhu Zhengkang.\quad \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}

\begingroup\small
\Needspace{9\baselineskip}\phantomsection
\endgroup
\end{document}